\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,pdftitle={Rainbow paths in properly edge-coloured graphs},pdfauthor={}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\gap}{\operatorname{gap}}

\title{Rainbow paths in properly edge-coloured graphs}
\author{Caihong Yang}
\date{}

\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Halfpap proposed a rainbow analogue of the Erd\H{o}s--Gallai theorem,
conjecturing that every properly edge-coloured graph with average
 degree $d$ contains a rainbow path of length $d-O(1)$.
Buci\'c, Frederickson, M\"uyesser, Pokrovskiy and Yepremyan proved
this conjecture asymptotically for $d$-regular graphs.
In this paper, we establish the conjecture asymptotically in full generality.

We also resolve Schrijver's conjecture for sufficiently large degrees:
every $d$-regular graph with a proper edge-colouring using exactly
$d$ colours contains a rainbow path with $d-1$ edges.
\end{abstract}

\section{An asymptotic rainbow Erd\H{o}s--Gallai theorem}\label{eg:chapter}

\subsection{The average-degree bound}\label{eg:sec:statement}
Throughout, graphs are finite, simple and undirected unless specified otherwise. A proper edge-colouring
assigns distinct colours to any two edges with a common end. A path
has distinct vertices, its length is its number of edges, and it is
rainbow if its edges have pairwise distinct colours. A single vertex
counts as a path of length zero. Write $\ell(G)$ for the maximum length
of a rainbow path in the given colouring of $G$. We use natural
logarithms throughout.

The Erd\H{o}s--Gallai theorem \cite{EG} guarantees a path of length at
least the average degree. Keevash, Mubayi, Sudakov and Verstra\"ete
\cite{KMSV} introduced the rainbow Tur\'an problem. For paths, define
\[
 F(d)=\min\{\ell(G): |V(G)|>0,\ 2e(G)\ge d|V(G)|,\ 
                      G\text{ is properly edge-coloured}\}.
\]
The estimate of Ergemlidze, Gy\H{o}ri and Methuku \cite{EGM} gives
$F(d)\ge 7d/18-O(1)$. Writing $P_k$ for the path with $k$ edges, let
$\ex^*(n,P_k)$ be the maximum number of edges in a properly coloured
$n$-vertex graph with no rainbow $P_k$. Halfpap
\cite[Conjecture~1.4]{Halfpap} conjectured that
$\ex^*(n,P_k)=kn/2+O_k(1)$ for each fixed $k\ge3$ as $n\to\infty$.
In particular, this would force a rainbow $P_k$ whenever the average
degree exceeds $k$. Indeed, disjoint copies of a counterexample would
give an unbounded excess over $kn/2$ for that fixed $k$.

Buci\'c, Frederickson, M\"uyesser, Pokrovskiy and Yepremyan
\cite[Theorem~1.5 and Section~8]{BFMPY} proved that every properly
edge-coloured $d$-regular graph contains a rainbow path of length
$(1-o(1))d$ and discussed the average-degree question.
For graphs of linear minimum degree the asymptotic lower bound also
follows from the path covering theorem of Liu, Xu and Yang \cite{LXY}.

\begin{theorem}\label{eg:thm:main}
For every $\eps>0$ there exists $d_0$ such that every properly
edge-coloured graph of average degree $d\ge d_0$ has a rainbow path
of length at least $(1-\eps)d$.
\end{theorem}

For completeness, the construction of Johnston and Rombach \cite{JR}
can be given as follows. For $k\ge3$ take the standard basis of
$\mathbb F_2^{k-1}$ together with the sum of the basis vectors.
These $k$ nonzero vectors are distinct and sum to zero. Join $x$ to
$x+s$ in colour $s$ for each of the vectors $s$. This is a properly
$k$-edge-coloured $k$-regular graph. A rainbow walk of length $k$
returns to its starting vertex. Taking $k=\lceil d\rceil$ gives the
upper bound $\lceil d\rceil-1$ for $d>2$.

\begin{corollary}\label{eg:cor:turan}
We have $F(d)=(1-o(1))d$ as $d\to\infty$. Moreover,
\[
 \ex^*(n,P_k)\le (1+o_k(1))\,kn/2
\]
uniformly in $n$. Equality holds to first order when $k\to\infty$
and $n/k\to\infty$.
\end{corollary}
\begin{proof}
The upper bound follows by applying Theorem~\ref{eg:thm:main} to a graph
without a rainbow $P_k$, with bounded average degrees covered
trivially as $k\to\infty$. Disjoint copies of $K_k$ together with
isolated vertices give at least $\lfloor n/k\rfloor\binom{k}{2}$
edges and contain no $P_k$.
\end{proof}

\subsubsection{Outline of the proof}

Place one token at each vertex and scan the colours in any order.
For each colour exchange the tokens along every edge of its matching.
The token positions are a permutation at every step. The trajectories
are rainbow walks of total length $2e(G)$. Repeated vertices are the
obstruction to using this argument directly.

We keep the permutation property and reject exchanges that would
create repetitions. We also group colours into random batches. In a
graph of bounded maximum degree relative to $d$, the short-term
behaviour of a token can be estimated using a random walk. A local
edge expansion condition makes the time spent in any one neighbourhood
small. A comparison with trajectories that ignore the rejections
bounds the cumulative effect of rejections, including those caused by
the token at the other end of a proposed exchange.

The degree restriction requires a separate argument. After removing
a small number of edges, we have low vertices of degree at most $Kd$
and an independent set of high vertices. We extract dense bipartite
subgraphs around small sets of high vertices. Their edges will be
accounted for by weights on the low vertices. A path ending at a low
vertex can be extended by nearly its weight under a condition on the
high vertices already used. In the remaining graph we pair edges at
high vertices within each batch. A symmetric upper bound on trajectory
probabilities gives control of previously visited high vertices, even
for a prescribed terminal position.

The three main lemmas concern dense graphs with endpoint weights,
extensions through dense bipartite subgraphs, and exchanges in the
remaining graph. In Section~\ref{eg:sec:proof} a maximisation over sets of low
vertices gives either the dense case or the required local expansion.

\subsubsection{Conventions}

For a graph $J$ we write $e_J(S)$ for the number of edges induced by
$S$, $e_J(S,T)$ for the number between disjoint sets, and
$\partial_J S=e_J(S,V(J)\setminus S)$. We write $N_J(v)$ for the
neighbourhood and $d_J(v,S)=|N_J(v)\cap S|$. The positive part of $z$
is $z_+=\max\{z,0\}$. All asymptotic estimates in a lemma are taken
as the real parameter $d$ tends to infinity with the constants chosen
there fixed. They are uniform in the order of the graph unless an
explicit bound on that order is imposed. We use $a\ll b$ to mean that
$a$ is chosen sufficiently small in terms of $b$ and the previously
fixed parameters.

\subsection{A dense graph with endpoint weights}

\begin{lemma}\label{eg:lem:dense}
Fix $C_0\ge1$ and $\tau>0$. Let $J$ be a nonempty properly
edge-coloured graph on at most $C_0d$ vertices, with a nonnegative
weight $w(v)$ at each vertex. For all sufficiently large $d$ there
is a rainbow path $P$ with an endpoint $x$ such that
\[
 e(P)+w(x)\ge \frac{2e(J)+\sum_{v} w(v)}{|V(J)|}-\tau d .
\]
\end{lemma}

\begin{proof}
For a nonempty set $S$ write
$D(S)=(2e_J(S)+\sum_{v\in S}w(v))/|S|$.
Choose $0<\gamma<1/4$ with $\gamma C_0<\tau/4$, and maximise
$D(S)-\gamma |S|$ over nonempty sets. Let $T$ attain the maximum,
put $m=|T|$, and let $x$ have maximum weight in $T$. Then
\begin{equation}\label{eg:eq:cut}
 D(T)\ge D(V(J))-\tau d/4,\qquad
 \partial_{J[T]} S\ge\gamma |S|(m-|S|)\quad(S\subseteq T).
\end{equation}
Indeed, for a proper nonempty $S\subset T$ multiply the optimality
inequalities for $S$ and $T\setminus S$ by their respective orders and
add. If $m\le\tau d/2$, just use $x$. Otherwise $m$ tends to infinity
and the graph $J[T]$ has minimum degree at least $\gamma(m-1)$.

\paragraph{Short connections.}
There are constants $D_0$ and $\sigma>0$ depending only on $\gamma$
such that for each pair $a,b$ of distinct vertices of $T$ there are
at least $\sigma m$ rainbow $a,b$-paths of length at most $D_0$ with
pairwise disjoint sets of internal vertices and pairwise disjoint
sets of colours. None uses $x$ internally.

Here are details. Forbid at most $\nu m$ internal vertices, including
$x$ if appropriate, and at most $\nu m$ colours, with
$\nu<\gamma^2/100$. Grow a set $S$ of vertices reached from $a$,
starting with $\{a\}$ and always excluding $b$. The witness path to
each reached vertex $z$ has all vertices in $S$, avoids forbidden
objects, and avoids the colour of $zb$ whenever this edge exists.
If the witness lengths are at most $i$, each $z\in S$ can extend to
every neighbour $u$ outside $S$ except for at most
$2\nu m+1+2i$ choices. Indeed we exclude $b$, forbidden objects, edges
$zu$ in witness colours, and vertices $u$ for which $ub$ has a witness
colour. The last condition costs at most $i$ choices by properness at
$b$, and $zu$ and $ub$ have distinct colours. While
$|T\setminus S|\ge\gamma m/2$, \eqref{eg:eq:cut} gives at least
$\gamma^2m|S|/4$ allowable extensions for bounded $i$ and large $m$.
Each new vertex receives at most $|S|$ of them. Thus within
$\lceil 4/\gamma^2\rceil+1$ rounds fewer than $\gamma m/2$ vertices
remain outside $S$. Some reached neighbour of $b$ has an allowable
edge to $b$, which completes its witness path. Taking
$D_0=\lceil 4/\gamma^2\rceil+3$ and greedily forbidding internal
vertices and colours of earlier paths proves the assertion, for
example with $\sigma=\nu/(3D_0)$.

Choose a small constant $p>0$ with $p<\gamma/20$ and
$10pC_0<\tau/4$. In $J[T]$, reserve every vertex other than $x$ and every colour
independently with probability $p$. Each candidate connection has
probability at least $p^{2D_0}$ of having all internal vertices and
all colours reserved. For a fixed pair these events are independent.
Chernoff bounds and a union bound over pairs give at least $\mu m$
such connections for every pair, where $\mu=\sigma p^{2D_0}/2$.
We may simultaneously assume that there are at most $2pm$ reserved
vertices and at most $2pm$ edges in reserved colours at each vertex,
again by properness and concentration.

Let $J'$ be obtained from $J[T]$ by deleting $x$, reserved vertices
and edges in reserved colours. Put $n'=|V(J')|$ and
$a'=2e(J')/n'$. We have
\[
 \delta(J')\ge\gamma n'/2,\qquad
 a'\ge 2e_J(T)/m-8pm-O(1).
\]
For the second bound at most $(2pm+1)m+pm^2$ edges were lost.

\paragraph{A rainbow path forest.}
We use the following consequence of Kahn's fractional matching theorem
\cite[Theorem~1.5]{Kahn}. In a hypergraph of fixed rank with a
fractional matching of total weight $s\to\infty$, if the sum of the
weights of the edges containing any given pair of distinct vertices
is uniformly $o(1)$, then there is a matching of size at least
$(1-o(1))s$. This is the case of a single constant objective function.

Fix an integer $L_0\ge3$ so large that
$1/L_0<\min\{\mu/(10D_0),\tau/(8C_0)\}$. Independently activate each
vertex $v$ of $J'$ with probability $p_v=d_{J'}(v)/n'$ and, if active,
assign it an independent uniform label in $\mathbb Z/L_0\mathbb Z$.
For each ordered pair $(u,v)$ with $uv\in E(J')$, keep the arc
$u\to v$ if both ends are active and the
label of $v$ is the successor of that of $u$. Form a three-partite
hypergraph with the two copies of the active vertices and the colours
as its parts. For each kept arc take the triple
$(u_{\rm out},v_{\rm in},c(uv))$ with weight
\[
                 \frac{L_0}{n'p_up_v}.
\]
Conditional on the activation and label of $u$, its outgoing copy has
expected load
\[
 \sum_{v\sim u}\frac{p_v}{L_0}\frac{L_0}{n'p_up_v}
       =\frac{d_{J'}(u)}{n'p_u}=1.
\]
The incoming copy has the same expectation. A colour appearing on
$m_c$ edges has expected load $2m_c/n'\le1$. For a given vertex copy
the conditional summands are independent, and for a colour the
summands indexed by its undirected edges are independent. Each term
is $O(1/n')$. Hoeffding's inequality and a union bound over the
$O((n')^2)$ vertices and colours give outgoing and incoming loads
$1+o(1)$ uniformly on the active vertices and all colour loads at most
$1+o(1)$. The number of active vertices is $a'+o(n')$ with high
probability. Fix such a choice. After scaling by a common factor
$1-o(1)$ this is a fractional matching of weight $a'+o(n')$.
Each pair occurs in at most one triple by simplicity and properness,
so Kahn's result gives a matching of size at least $a'-o(n')$.

A matching uses each vertex at most once in each role and each colour
at most once. The selected arcs therefore give a rainbow union of
directed paths and cycles.
Every cycle has length at least $L_0$. Break each by deleting one arc.
The number of path components, including isolated active vertices, is
at most $n'/L_0+o(n')$, and at least $a'-n'/L_0-o(n')$ edges remain.
Starting at $x$, use the reserved connections to concatenate the
nontrivial paths in any order. All internal vertices and colours
of the connections are disjoint from the entire path forest by the
choice of $J'$. Each previously used internal vertex or colour
rules out at most one candidate for the current pair. Fewer than
$2D_0(n'/L_0+o(n'))<\mu m$ candidates are lost, and $x$ never occurs
as an internal vertex. This proves the required concatenation.
Adding $w(x)\ge m^{-1}\sum_{v\in T}w(v)$ and using \eqref{eg:eq:cut}
now gives the assertion.
\end{proof}

\subsection{Extensions through dense bipartite subgraphs}\label{eg:sec:ext}

We use two disjoint sets $L$ and $H$ of vertices, called low and high
vertices. Write $R$ for a bipartite graph whose edges will be used
for extensions. A rectangle $(A_i,B_i)$ consists of a specified
bipartite subgraph of $R$ with sides $A_i\subseteq L$ and
$B_i\subseteq H$. The edge sets of different rectangles will be
disjoint, but their vertex sets may overlap arbitrarily.

\begin{lemma}\label{eg:lem:ext}
Fix $K\ge1$, $0<\tau<1/10$ and $0<\alpha<1$. For all sufficiently
large fixed $R_0$ and all sufficiently large $d$ the following holds.
Let a properly edge-coloured graph on $L\cup H$ have $H$ independent
and all low degrees at most $Kd$. Suppose $R$ is a union of
edge-disjoint rectangles as above with
\[
 |A_i|=\lceil R_0d\rceil,\qquad \alpha d\le |B_i|\le Kd,
 \qquad d_{R_i}(y)\ge\alpha d\quad(y\in A_i),
\]
where $R_i$ denotes the specified subgraph in rectangle $i$.
There are a set $H_0\subseteq H$, a set $Z$ of colours, nonnegative
integers $b_x\le Kd$ for $x\in L$, and sets $Y_x\subseteq L$ of
size at most $d^{O(1)}$ such that
\begin{enumerate}
\item at most $\tau d|L|$ edges outside $R$ meet $H_0$ or have
      colour in $Z$, and $\sum_{x\in L} b_x\ge e(R)-\tau d|L|$,
\item if $P$ is a rainbow path ending at $x\in L$, avoiding $H_0$
      and $Z$, and $T=V(P)\cap H$ satisfies
\begin{equation}\label{eg:eq:clean}
        |T\cap N_R(y)|<\tau d\quad\text{for each }y\in Y_x,
\end{equation}
then $P$ can be extended from $x$ using edges of $R$ to a rainbow path
of length at least $\min\{d,e(P)+2b_x-8\tau d\}$.
\end{enumerate}
The exponent in the bound for $|Y_x|$ depends only on the fixed
parameters.
\end{lemma}

\begin{proof}
Every low vertex belongs to at most $J=\lceil K/\alpha\rceil$
rectangles. In particular
\begin{equation}\label{eg:eq:area}
 \sum_i |A_i||B_i|\le JKd|L|.
\end{equation}
We choose constants satisfying
\[
 0<\kappa<\frac{\tau}{100JK},\qquad
 0<p\ll\kappa^2,\qquad
 \eta\ll pq\kappa,\qquad q\ll\kappa\sqrt\eta .
\]
For instance, take $q=\eta^{3/4}$ with $\eta$ sufficiently small after
$p$. Further smallness requirements below are in this same order.

\paragraph{Regular pairs.}
A pair of sets $(A,B)$ of edge density $r$ is $\eta$-regular if the
density on each $A'\times B'$ with $|A'|\ge\eta |A|$ and
$|B'|\ge\eta |B|$ differs from $r$ by at most $\eta$. We use a
partition with a bound on the number of parts independent of the
ratio between the side lengths. To see this directly, partition the
two sides separately. The sum of the squared cell densities weighted
by relative cell areas is at most one. If irregular cells have total
relative area more than $\eta$, refine each side by all witnessing
subsets. The increase on an irregular cell, relative to its area, is
at least $\eta^4$ by the variance identity, since a witness has
relative area at least $\eta^2$ and density difference greater than
$\eta$. Refinement elsewhere never decreases this sum. Thus at most
$\lceil\eta^{-5}\rceil$ rounds suffice, and a bound $m$ for the number
of parts on each side changes to at most $m2^m$ per round. Let $m_0$
be a resulting bound starting at one.

Apply this to the specified graph of each rectangle. Discard cells
involving a part smaller than $\eta/m_0$ times its own side, irregular
cells, and cells of density below $2\kappa$. The discarded edge count
is at most $(3\eta+2\kappa)\sum_i|A_i||B_i|$. In each remaining cell
$(A,B)$ we have
\begin{equation}\label{eg:eq:cellsize}
   |A|\ge\lambda R_0d,\qquad |B|\ge\lambda d,\qquad
   \lambda=\alpha\eta/m_0.
\end{equation}
In particular $\lambda$ is fixed before choosing $R_0$. Call a row
$y\in A$ eligible for this cell if its degree in the cell is at least
$\kappa |B|$. Fewer than $\eta|A|$ rows are ineligible, by regularity.
Only eligible rows will contribute to the weights. We keep the original
cell for degree and regularity estimates.

\paragraph{Reserved vertices and colours.}
Select high vertices independently with probability $p$ to form $H_0$,
and colours independently with probability $q$ to form $Z$,
independently also of the vertex choices. Discard any cell which
fails one of the following conditions.
\begin{itemize}
\item $|H_0\cap B|\le2p|B|$.
\item Each eligible row has at least $pq\kappa |B|/2$ edges to
      $H_0$ with colour in $Z$.
\item Each row has at most $2q|B|$ edges in $Z$, and each column
      has at most $2q|A|$ edges in $Z$.
\end{itemize}
For a given row all its edges have distinct colours and distinct
high ends, so the selections in the second condition are independent
along the row. The first and third conditions also follow with high
probability by Chernoff bounds and properness. By \eqref{eg:eq:cellsize}
and the upper bounds on the original side lengths, the failure
probability for each cell is $\exp(-\Omega(d))$. The expected total
area discarded here is $o(d|L|)$ by \eqref{eg:eq:area}. The expected
number of edges outside $R$ lost to $H_0$ or $Z$ is at most
$(p+q)Kd|L|$. Fix a choice for which the sum of these two costs is at
most $\tau d|L|/4$, possible by the parameter choices.

\paragraph{Assigning the weights.}
Start with all low vertices present. While the set $S$ of present
vertices is nonempty, keep a cell active if its set $A_S$ of present
eligible rows has size at least $\sqrt\eta |A|$. Once inactive it
stays inactive. The score of a present low vertex is the sum of its
degrees over active cells in which it is eligible. Remove a vertex
$x$ of minimum score and record that score as $b_x$. When a cell
becomes inactive its as yet uncounted eligible rows account for at
most $\sqrt\eta |A||B|$ edges. All eligible edges still in active
cells are counted upon removal of their low end. Thus
\[
 e(R)-\sum_x b_x
 \le \big(4\eta+2\kappa+\sqrt\eta\big)JKd|L|+\tau d|L|/4
 \le \tau d|L|.
\]
In the state just before removing $x$ every present vertex has score
at least $b_x$. In extending from $x$, freeze this state, including
the set $S$ and the active cells. The sum of the sizes of the high
sides of cells containing any one row is at most $JKd$, since within
one original rectangle the corresponding high parts are disjoint.

\paragraph{Which low vertices require a check.}
Make a graph on $L$ by joining low vertices belonging to a common
original $A_i$. Its maximum degree is at most $J\lceil R_0d\rceil$.
Take $Y_x$ to be the ball of radius
$s=\lceil 4/(\kappa\lambda)\rceil+2$ about $x$ in this graph.
It has size at most $(1+J\lceil R_0d\rceil)^s$. We extend in stages,
each inside a single cell, so the starting vertex of stage $j$
lies within distance $j-1$ of $x$.

\paragraph{Extension inside one cell.}
At any time stop if the total length has reached $d$. At a low
vertex also stop when the number $t$ of newly used high vertices
is at least $b_x-4\tau d$. Each new high vertex then accounts for
two additional edges. We show that these stopping rules can be met.

Suppose a stage is to begin at $y\in S\cap Y_x$ with
$t<b_x-4\tau d$. Among the edges contributing to the score of $y$,
at least
\[
 b_x-t-\tau d-2pJKd>2\tau d
\]
have high ends which are unused and outside $H_0$, by
\eqref{eg:eq:clean}. The rectangles are edge-disjoint and the graph is
simple, so each excluded high vertex costs at most one edge at $y$.
There is an active cell $(A,B)$ in which $y$ is eligible with at least
$\kappa|B|$ such high neighbours. Fix a set $B^*$ of
$\lceil\kappa |B|\rceil$ of them. Their edge colours at $y$ may
already be used.

Call a column good if it has at least $\kappa |A_S|$ neighbours
in $A_S$. Fewer than $\eta|B|$ columns are bad, by regularity.
Enter a good high vertex $h$ from $y$ on an edge using both $H_0$
and $Z$. The original path avoided both reserves. Only the first
edge of each stage will use a reserved colour, and only its high end
will be a reserved high vertex. Each earlier stage thus excludes at
most two more choices in this row. The second reservation condition
and $\eta\ll pq\kappa$ guarantee an entrance for all stages up to $s$.

We next use $\lceil\kappa |B|/3\rceil$ ordinary high vertices of
$B^*$, unless we stop earlier. At each step let $U'$ consist of the
good unused columns of $B^*$. Throughout these choices
$|U'|\ge\kappa|B|/2$ for large $d$. From the current good high vertex
$h$ we seek a new row $z\in A_S$ followed by a column $h'\in U'$.
At least $\kappa\sqrt\eta |A|$ rows of $A_S$ are adjacent to $h$.
Exclude the following rows from these candidates.
\begin{itemize}
\item Rows already visited, or joined to $h$ in a used colour or a
      colour in $Z$. There are at most $2d+2+2q|A|$ of these.
\item Rows with fewer than $\kappa^2|B|/2$ neighbours in $U'$.
      There are fewer than $\eta|A|$ by regularity.
\item Rows with at least $\kappa^2|B|/8$ edges to $U'$ in colours
      already used. Each used colour occurs at most $|B|$ times
      in the cell, so there are at most $8d/\kappa^2$ such rows.
\end{itemize}
These exclusions leave a choice by \eqref{eg:eq:cellsize}, since
$2q+\eta\ll\kappa\sqrt\eta$ and $R_0$ can be taken so large that
$\kappa\sqrt\eta\,\lambda R_0>100/\kappa^2$.
At the chosen row, at most another $2q|B|$ edges are in $Z$.
The new edge $hz$ cannot share its colour with another edge at $z$.
Thus a new edge $zh'$ in an unused colour outside $Z$ exists, with
$h'$ a good column. If a low-vertex stopping rule applies at $z$,
we omit this last edge. At the end of the stage take just a final
step from the last good column to a fresh row of $A_S$, using
the first exclusion above.

Each completed stage consumes at least $\kappa\lambda d/3$ high
vertices, and its last low vertex is present in the frozen state.
Thus before more than $s$ stages could be needed the length would
already reach $d$. All stage starts satisfy \eqref{eg:eq:clean}, and
the length gained when the second stopping rule applies is
$2t\ge 2b_x-8\tau d$. This proves the lemma.
\end{proof}

\subsection{Random exchanges}\label{eg:sec:exchange}

The next lemma accounts for the edges that remain after the dense
rectangles have been removed. In addition to controlling the total
length, we need information about the path ending at each prescribed
low vertex.

\begin{lemma}\label{eg:lem:exchange}
Fix $K\ge1$ and $0<\tau<1/10$. There are constants $C_0\ge1$ and
$0<\alpha<1$ with the following property. For every fixed $R_0\ge1$
one can choose $M$ sufficiently large so that the conclusion below
holds for all sufficiently large $d$.

Let a properly edge-coloured graph with low set $U$ of size $N\ge1$
and independent high set $H$ have low-vertex graph $J$ and bipartite
graph $C$ between $U$ and $H$. Write $c(u)=d_C(u)$ and
$D_h=d_C(h)$ for $u\in U$ and $h\in H$. Suppose
\begin{align}
 d_J(u)+c(u)&\le Kd,\qquad D_h\ge Md,\label{eg:eq:bounds}\\
 |\{u\in U:d_C(u,B')\ge\alpha d\}|&\le 2R_0d
      &&(B'\subseteq H,\ |B'|\le Kd),\label{eg:eq:badsparse}\\
 \partial_J S+\sum_{u\in S}c(u)&\ge\tau d|S|
      &&(S\subseteq U,\ 0<|S|\le C_0d).\label{eg:eq:expand}
\end{align}
If the graph contains no rainbow path of length at least $d$, there
is a random family $(P_x:x\in U)$ of rainbow paths, each ending at
its index $x$, satisfying
\begin{align}
  \E\sum_{x\in U} e(P_x)&\ge 2e(J)+2e(C)-\tau Nd,\label{eg:eq:total}\\
  \PP\big(|V(P_x)\cap B'|\ge\tau d\big)&\le e^{-d}
      &&(x\in U,\ B'\subseteq H,\ |B'|\le Kd).\label{eg:eq:occupation}
\end{align}
No disjointness between different paths is required.
\end{lemma}

\begin{proof}
We give the estimates with adjustable constants and specify their
order of choice at the end of the proof. Choose $0<\rho<1/2$,
$A\ge4K/\rho$, and $0<\delta<\tau$. Set
\[
 B=\lceil Ad\rceil,\qquad m=\lfloor(1-\rho)B\rfloor.
\]
Independently put each colour into a uniform one of $B$ batches,
numbered $0,\ldots,B-1$. Process the first $m$ batches in order.
Let $\cF_j$ record the colours in all batches before $j$ and all
random pairings made there. Given $\cF_j$, each still unexposed
colour independently belongs to the current batch with probability
$q_j=(B-j)^{-1}\le1/(\rho Ad)$.

\subsubsection*{Exchanges and the reference moves}

Start with one token at each vertex of $U$. Write $X_i(j)$ for the
position of token $i$ just before batch $j$, with $X_i(m)$ its final
position. The history includes all vertices visited, including high
vertices traversed during two-edge moves. Edges are exposed when their
colour is exposed, whether they are used or discarded.

\begin{enumerate}
\item Before exposing batch $j$, ignore for this batch each high
vertex $h$ whose remaining degree $D'_h$ is less than $\rho D_h/2$.
For every other $h$, uniformly pair its edges in the current batch,
leaving one uniformly chosen edge unpaired if necessary. Do this
independently at different stars using fresh random choices independent
of the colour assignments and earlier random choices. The pair
$uh,hv$ proposes an exchange between $u$ and $v$ along $uhv$.
Each edge $uv$ of $J$ in the batch proposes a direct exchange.
\item At each low vertex count all incident edges in the batch,
including unpaired and ignored ones. Cancel any proposal incident with
a low vertex of count at least two. The remaining proposals form a
matching on the low vertices.
\item Execute each remaining exchange unless one of its two tokens
would revisit a vertex. In that case both tokens stay in place.
\end{enumerate}

This rule preserves a permutation of the tokens. Each path is simple
and rainbow, since a token moves at most once per batch and the two
edges of a paired move have different colours. Denote the path of
the token at position $x$ after the process by $P_x$.

We will also use a random map $f_j$ on $U$ determined by the same
batch and pairings. A reference move from $u$ follows its proposal
if there is exactly one incident edge of the batch at $u$ and that
edge gives a proposal. Otherwise it stays. It ignores conflicts at
the destination and both token histories. These maps need not be
permutations. The choice to test uniqueness only at the source is
useful, as an edge at the destination may have the same colour as an
edge used at the source of a two-edge move. Write
\[
 R_{i,j}=\ind_{\{X_i(j+1)\ne f_j(X_i(j))\}}.
\]

For both true and reference moves, the conditional probability of a
specified direct move is at most $1/(\rho Ad)$. For a specified
two-edge move $uhv$ it is at most
\begin{equation}\label{eg:eq:step}
 \frac{4}{\rho^2 AdD_h}.
\end{equation}
Indeed, conditional on $uh$ being in the batch, each of the other
$D'_h-1$ unexposed edges at $h$ has the same chance to be its partner
before the cancellations. Their colours are distinct. For a nonignored
star, $D'_h-1\ge\rho D_h/4$ for large $d$.

\subsubsection*{Counting trajectories backwards}

Put $a_0=4/(A\rho^2)$. Assign a weight of one to holding, $a_0/d$
to a direct move and $a_0/(dD_h)$ to a two-edge move through $h$.
Let $W$ be the symmetric matrix on $U$ summing these weights, keeping
track of the different choices of an intermediate vertex when
expanding products. Its row and column sums are at most
$R_*=1+a_0K$. Conditional step bounds show, by successive conditioning,
that the probability of any specified trajectory from a specified
start is at most the product of its weights.

For $B'\subseteq H$, $|B'|\le Kd$, let $Q$ consist of the terms of
$W$ corresponding to moves through $B'$. Each entry of $Q$ is at most
$a_0K/(Md)$, every row sum is at most $a_0 K$, and outside a set of
size at most $2R_0d$ the row sums are at most $a_0\alpha$.
Consequently for all integers $r\ge0$,
\begin{equation}\label{eg:eq:pair}
 \|QW^r Q\|_{\infty\to\infty}
 \le R_*^r a_0^2\left(K\alpha+\frac{2K^2R_0}{M}\right).
\end{equation}
In fact a row of $QW^r$ has total mass at most $a_0KR_*^r$ and
largest entry at most $a_0KR_*^r/(Md)$, by the column sums of $W$.
Apply the row bounds for the final $Q$ separately on the exceptional
set and its complement.

Fix $x\in U$ and $0\le j\le m$. The unique token now at $x$ has
a random set $T_x(j)$ of previously visited high vertices. Let $k$
be the largest even integer at most $\delta d$. For $j\ge k$, mark
$k$ times at which the trajectory uses $B'$. Sum the product bounds
over starting vertices and trajectories ending at $x$, in reverse
order. This is allowed by symmetry of the matrices of weights. It
does not require reversibility of the process. Pair consecutive
marked times in this reverse order and apply \eqref{eg:eq:pair}, using
the row bound $R_*$ at all other steps. We get
\begin{equation}\label{eg:eq:reverse}
 \PP(|T_x(j)\cap B'|\ge\delta d)
 \le 2^B R_*^B
 \left[a_0^2\left(K\alpha+\frac{2K^2R_0}{M}\right)\right]^{k/2}.
\end{equation}
For $j<k$ the probability is zero. For fixed $K,A,\rho,\delta$, choose
$\alpha$ sufficiently small and then, for each $R_0$, choose $M$
sufficiently large to make this bound at most $e^{-d}$. This gives
\eqref{eg:eq:occupation} and the same estimate with threshold $\delta d$
at every time. The estimates are for prescribed $x,B',j$ individually. In particular,
no union bound over all possible high vertex sets is being taken.

\subsubsection*{Losses and discrepancies}

Let $\cH_i(j)$ be the set of low vertices already visited by token $i$,
including $X_i(j)$, and put
\[
 u_i(j)=d^{-1}\max_{v\in U}|\cH_i(j)\cap N_J(v)|,\qquad
 u(j)=\frac1N\sum_i \E u_i(j).
\]
For $l\le m$ put
$D(l)=\E\sum_i\sum_{j<l} R_{i,j}$.
We use the following estimates.
\begin{align}
 D(l)&\le E_0Nd+\frac{2N}{\rho A}\sum_{j<l}u(j),
       \label{eg:eq:disc}\\
 2e(J)+2e(C)-\E\sum_x e(P_x)
 &\le \big(2\rho K+E_1\big)Nd+
            \frac{8N}{\rho A}\sum_{j<m}u(j),\label{eg:eq:lenloss}\\
 E_0&=O_{K,\rho}(A^{-1}+\delta+M^{-1})+o(1),\nonumber\\
 E_1&=O_{K,\rho}(A^{-1}+\delta+A/M)+o(1).\nonumber
\end{align}
The constants in these two big-O estimates are independent of
$A,\delta,M,C_0,R_0$ and $\alpha$ once \eqref{eg:eq:reverse} is at most
$e^{-d}$.

To verify the estimates, a direct exchange contributes two edges to
the total length and a paired exchange contributes four. Each unused
edge costs two. The expected loss from the unexamined batches is at
most $2(\rho+1/B)KNd$. Each star is ignored at some stage with
probability at most $\exp(-\Omega_\rho(D_h))$ by a binomial lower
tail bound at the last processed batch. Its entire expected cost is
therefore negligible after summing over stars, since $\sum_h D_h\le KNd$.
At most $B$ edges per star are lost to odd batch sizes, and there
are at most $KN/M$ stars. If $g$ incident edges occur at a low
vertex in one batch, count $g\ind_{\{g\ge2\}}\le g(g-1)$ incidences
there. Summed over batches and vertices the expectation is at most
$NK^2d^2/B$, since incident colours are distinct. Each such
incidence costs at most four units of length and at most two
discrepancies. The tail, the ignored stars and the odd unpaired edges
create no discrepancies with the reference maps.

At a low position $x$ the number of neighbours in $C$ already
visited by its token is at most $\delta d$ except on an event of
probability at most $e^{-d}$, by \eqref{eg:eq:reverse} with $B'=N_C(x)$.
Each such edge is exposed with conditional probability at most
$1/(\rho Ad)$. The expected number of rejections caused by a repeated
high vertex is therefore $O_\rho(\delta)Nd+o(Nd)$, using the trivial
bound $Kd$ on the exceptional event. A two-edge move landing at a
previously visited low vertex costs a further $O_{K,\rho}(Nd/M)$ in
expectation. Indeed the path has length less than $d$ by hypothesis.
There are at most $d+1$ such low vertices and $Kd$ choices of a star,
so \eqref{eg:eq:step} gives $O_{K,\rho}(1/(AM))$ per source and batch.

Finally, conditional on the history, at most $d u_i(j)$ direct edges
at the current position lead to low vertices already visited by
token $i$. Each is exposed with probability at most $1/(\rho Ad)$.
A rejection caused by one token affects at most two tokens. These
counts prove \eqref{eg:eq:disc} and \eqref{eg:eq:lenloss} with room in the
last coefficient.

\subsubsection*{A local estimate for reference trajectories}

Fix a constant $\ell\ge1$ and set $w_0=\lceil A\ell\rceil$.
In this part $v\in U$ is fixed, $S=N_J(v)$, and $Y$ is the set of
vertices at distance at most $w_0+1$ from $S$ in $J$. The case of
empty $S$ is trivial. We have $|Y|\le (Kd+1)^{w_0+3}$.
Let $J_j$ and $C_j$ be the graphs of unexposed edges at time $j$.
Include even those stars that might subsequently be ignored.
Let $L(J_j)$ be the graph Laplacian and define
\[
 H_j=L(J_j)+\diag(d_{C_j}(u):u\in U),\qquad
 H_j^Y=H_j[Y,Y].
\]
The principal submatrix retains the diagonal contributions of edges
leaving $Y$. Write $G(v,j)$ for the $\cF_j$-measurable event that
\begin{equation}\label{eg:eq:good}
 \|H_j^Y-(1-j/B)H_0^Y\|_{\op}\le\tau\rho d/4
 \quad\text{and}\quad
 d_{C_j}(h)\ge3\rho D_h/4
 \ \text{for all }h\in N_C(Y).
\end{equation}
Here $N_C(Y)$ is the union of the $C$-neighbourhoods of the vertices
of $Y$. The notation $H_0$ in this proof denotes the initial matrix.

For fixed $v,j$ the failure probability in \eqref{eg:eq:good} is
$\exp(-\Omega(d))$. Indeed the contribution of a colour to $H_0^Y$
is a positive semidefinite matrix of norm at most two. This follows
from properness, since its low edges are a matching and its high
edges have disjoint low ends outside that matching. The sum of the
squares of the contribution matrices has norm at most
$2\|H_0^Y\|_{\op}\le4Kd$. Colour indicators of remaining unexposed at
time $j$ are independent with common mean $1-j/B$. The self-adjoint
matrix Bernstein inequality \cite[Theorem~1.4]{Tropp}, applied to both
signs, bounds the first failure probability by
$2|Y|\exp(-\Omega_{K,\rho,\tau}(d))$.
The second estimate follows by Chernoff bounds and
$|N_C(Y)|\le Kd|Y|$. In particular the bound is uniform in $N$.

For $j+r\le m$, the reference trajectory starting at $z$ at time $j$
is given by $f_{j+r-1}\circ\cdots\circ f_j(z)$, with the identity for
$r=0$. On $G(v,j)$ we claim that, conditionally on $\cF_j$, for every
start $z$ and every $0\le r\le w_0$ the probability that this reference
trajectory is in $S$ at time $j+r$ is at most
\begin{equation}\label{eg:eq:h}
 h_r=a\exp(-br/A)+\zeta+o(1),
\end{equation}
where $a\ge1$ and $b>0$ depend only on $K,\tau,\rho$, and
\begin{equation}\label{eg:eq:zeta}
 \zeta=\sqrt{2K/C_0}+
 O_{K,\rho}\left(\frac{\ell}{A}+\frac{A\ell}{M}
               +\frac{\ell\exp(O_{K,\rho}(\ell))}{M}\right).
\end{equation}
The error terms can be taken nonnegative and uniform for these
times and starts. We prove this claim in three steps.

\paragraph{Freezing the transition matrix.}
First consider only trajectories with no move through a high vertex.
Kill the reference trajectory on its first such move or on exiting
$Y$. If $z\notin Y$ or a trajectory exits $Y$, it cannot reach $S$
using only direct moves in the available number of steps. For starts
in $Y$ compare the killed trajectory with the fixed substochastic
symmetric matrix
\[
                          P=I-q_j H_j^Y.
\]
The condition on $A$ and $\|H_j^Y\|_{\op}\le2Kd$ ensure $0\le P\le I$
in the positive semidefinite order.

At an intermediate time $k$ in this window, given $\cF_k$, consider
the conditional row at $u\in Y$. Its distance in $\ell^1$ from the
corresponding row of $I-q_kH_k^Y$ is
\begin{equation}\label{eg:eq:row}
                   O_{K,\rho}(A^{-2}+M^{-1})
\end{equation}
if all stars meeting $Y$ still have remaining degree at least
$\rho D_h/2$. In fact an ideal step assigns mass $q_k$ to each
remaining incident edge, with moves through stars or out of $Y$
going to a cemetery state. The mass lost to multiple edges at the
source is at most $(Kd)^2q_k^2$. For a remaining star edge $uh$,
the probability that it appears and is left unpaired is at most
\[
 q_k\,\E\frac{1}{1+\Bin(d_{C_k}(h)-1,q_k)}
 =\frac{1-(1-q_k)^{d_{C_k}(h)}}{d_{C_k}(h)}
 \le\frac{2}{\rho D_h}.
\]
Summing at $u$ gives \eqref{eg:eq:row}, including the corresponding
change to holding probability. This calculation does not impose
uniqueness at the destination.

Given $\cF_j$ on $G(v,j)$, with conditional probability $1-o(1)$
in the next $w_0$ batches every low vertex of $Y$ loses at most
$\lceil\log d\rceil$ incident unexposed edges, and every relevant
star loses at most $\rho D_h/4$. For the former use a binomial upper
tail with mean at most $Kd w_0/(\rho B)$, and for the latter use a
binomial tail with at most $D_h$ trials and success probability at
most $w_0/(\rho B)$. Both bounds allow a union over the polynomially
many local vertices and stars. Until either threshold fails, the
absolute row sums of $H_k^Y-H_j^Y$ are at most $2\lceil\log d\rceil$,
and $|q_k-q_j|\le w_0/(\rho B)^2$. Thus replacing the intermediate
matrix by $P$ costs $o(1)$ per row.

For clarity, the future high-probability event is not used as a
conditioning event. At each step, subtract from the actual
subprobability law at the next time the current law multiplied by
$P$. Its $\ell^1$ norm is bounded by the expected conditional row
error, using the trivial bound two once a threshold has failed.
Since $P$ contracts the $\ell^1$ norm of signed row vectors, the
total error over the window is at most
\begin{equation}\label{eg:eq:freeze}
 O_{K,\rho}(\ell/A+A\ell/M)+o(1).
\end{equation}

\paragraph{Decay for the frozen matrix.}
Write $\beta=\tau\rho/2$. By \eqref{eg:eq:expand} and \eqref{eg:eq:good},
for $D\subseteq Y$ with $|D|\le C_0d$ we have
$\ind_D^{\mathsf T}H_j^Y\ind_D\ge\beta d|D|$.
In particular each diagonal entry is at least $\beta d$.
For a nonnegative function $g$ on $Y$ supported on at most $C_0d$
points this implies
\begin{equation}\label{eg:eq:energy}
             g^{\mathsf T}H_j^Yg\ge
                  \frac{\beta^2d}{2K}\|g\|_2^2.
\end{equation}
To see this, represent the diagonal killing terms and edges leaving
$Y$ by edges to a cemetery vertex at which $g=0$, with multiplicity.
Sum $|g(u)^2-g(v)^2|$ over the edges in this representation. Integrating
the cut bound over the level sets of $g^2$ gives a lower bound
$\beta d\|g\|_2^2$. Cauchy--Schwarz bounds the square of the sum by
$(g^{\mathsf T}H_j^Yg)\,2Kd\|g\|_2^2$.

For any subprobability vector $f$ let $g=(f-1/(C_0d))_+$ coordinatewise.
It has support of size at most $C_0d$. Truncation decreases the
energy, and $\|f\|_2^2\le 2\|g\|_2^2+2/(C_0d)$.
Using $P^2\le P$ and $q_j\ge 1/(2Ad)$ now gives, for a constant
$c_1>0$ depending only on $K,\rho,\tau$,
\begin{equation}\label{eg:eq:decay}
 \|Pf\|_2^2\le (1-c_1/A)\|f\|_2^2+
                    \frac{2c_1}{AC_0d}.
\end{equation}

For the walk with transition matrix $P$, include killing as a departure.
The probability of no departure from its initial vertex in the first
$\lfloor r/2\rfloor$ steps is at most
$\exp(-\beta\lfloor r/2\rfloor/(2A))$. Conditional on the time of
the first departure, the distribution on the surviving vertices
immediately afterwards has mass at most one and maximum coordinate
at most $1/(\beta d)$. Here the probability of being killed is
retained as missing mass. Thus its squared $\ell^2$ norm is at most
$1/(\beta d)$. Iterating \eqref{eg:eq:decay} for at least $r/2$ more
steps in the case of an early departure, and using $|S|\le Kd$ and
Cauchy--Schwarz, bounds the mass in $S$ by
\[
              a\exp(-br/A)+\sqrt{2K/C_0}
\]
with the asserted dependencies of $a,b$. The first departure
argument removes any need for a time interval growing with $d$.

\paragraph{Trajectories using a star.}
At a specified step, from any position, the conditional probability
of making a star move to any one specified vertex is at most
$4K/(\rho^2 AMd)$ by \eqref{eg:eq:step}. This also bounds the mass at a
specified destination from paths whose first star move occurs at
that step. For the remaining steps the entrywise upper bound $W$
applies to the reference process as well. Its column sums are at most
$R_*$. Thus the probability of reaching $S$ after some star move is
at most
\[
 w_0 |S|\,\frac{4K}{\rho^2 AMd}R_*^{w_0}
       =O_{K,\rho}\big(\ell\exp(O_{K,\rho}(\ell))/M\big).
\]
Together with \eqref{eg:eq:freeze} this proves \eqref{eg:eq:h}.

\subsubsection*{Controlling the effect of rejected exchanges}

Choose the parameters so that $(w_0/A)\zeta\le1$, as will be possible
below. The geometric sum in \eqref{eg:eq:h} then gives
\begin{equation}\label{eg:eq:L}
              1+\sum_{r=0}^{w_0-1}h_r\le A L_*
\end{equation}
for all sufficiently large $d$, with $L_*$ depending only on
$K,\tau,\rho$. In particular $L_*$ is independent of $\ell$ and $A$.
We next prove the bound
\begin{equation}\label{eg:eq:feedback}
 u(l)\le \frac{K}{\rho}h_{w_0}
       +\frac{KL_*}{\rho Nd}D(l)+o(1)
             \qquad(0\le l\le m).
\end{equation}
Two issues here are that the neighbourhood maximising $u_i(l)$ is
random, and that one token's move can be blocked by another token.

Fix a token $i$. For now let $S=N_J(v)$ be a specified target. For
$t\le j$ let $\xi_{t,j}(v)$ be the indicator of being in $S$ at time
$j$ for the reference trajectory started at the true position
$X_i(t)$ at time $t$, using the actual future maps. In particular
$\xi_{j,j}(v)=\ind_{\{X_i(j)\in S\}}$. When $R_{i,p}=0$ the
trajectories started at $p$ and $p+1$ agree from $p+1$ onwards.
When $R_{i,p}=1$ the increase in their indicators is at most
$\xi_{p+1,j}(v)$. Telescoping, for $j\ge w_0$ we have
\begin{equation}\label{eg:eq:tel}
 \ind_{\{X_i(j)\in S\}}
 \le \xi_{j-w_0,j}(v)
     +\sum_{p=j-w_0}^{j-1} R_{i,p}\,\xi_{p+1,j}(v).
\end{equation}

Register $v$ when the token first lies in $N_J(v)$, including time
zero, ordering ties by a fixed ordering of $U$. There are at most
$(m+1)\lceil Kd\rceil$ registrations per token. For each registration
index $k$, at time $t$ let $v_k(t)$ be its target if it has been
registered and a dummy otherwise. This variable is $\cF_t$-measurable.
Let $I_k(t)$ indicate that the target is registered and
$G(v_k(t),t)$ holds. Dummy terms are set to zero.

For the first term of \eqref{eg:eq:tel}, use $t=j-w_0$ and multiply
$\xi_{t,j}(v_k(t))$ by $I_k(t)$. For a term in the sum use $t=p+1$
and multiply by $I_k(t)R_{i,t-1}$. In both cases the multiplier,
denoted $Z_t$, is $\cF_t$-measurable. For fixed lag $r=j-t$ the
variables
\[
 Z_t\Big(\xi_{t,j}(v_k(t))-
            \E[\xi_{t,j}(v_k(t))\mid\cF_t]\Big)
\]
are bounded by one in absolute value, measurable at time $j$ and
centred given $\cF_t$. Splitting $j$ into residue classes modulo
$w_0+1$ makes them martingale differences within each class, since
the previous terminal time precedes $t$. On the support of $Z_t$
the conditional expectation is at most $h_r$ by \eqref{eg:eq:h}.
No independence between a past rejection and the current position
is required.

Azuma's inequality, with deviation $d^{2/3}$, followed by a union
bound over registration indices, lags, residue classes and prefixes
of the time interval, gives a failure probability $o(1)$ for this
token. Indeed the number of indices is polynomial in $d$ and each
individual tail is at most $2\exp(-\Omega(d^{1/3}))$ with all
parameters fixed. Separately discard tokens that at any point register
a target for which \eqref{eg:eq:good} fails at any time. For each such
target at most $(m+1)Kd$ tokens can register it, since at each time
the positions are a permutation. By the fixed-target failure bounds,
the expected number discarded is at most
$N(m+1)^2Kd\exp(-\Omega(d))=o(N)$. The same conclusion holds for
tokens failing the martingale estimates by summing their probabilities.
This use of expectations allows $N$ to be arbitrarily large.

For a remaining token, a target first registered at $j_0$ has zero
occupation before $j_0$. Charge the next at most $w_0$ times trivially.
For $j\ge j_0+w_0$ all terms in \eqref{eg:eq:tel} refer to the registered
target. We may sum the nonnegative terms with their registration
indicators over the whole prefix, since any extra terms only increase
the upper bound. The first term contributes at most
$l h_{w_0}+o(d)$ for times $j<l$. For each lag $r<w_0$, the terms
with multiplier $R_{i,t-1}$ contribute at most
$h_r\sum_{p<l}R_{i,p}+o(d)$. Consequently, simultaneously for all
targets and all $l$,
\begin{equation}\label{eg:eq:time}
 \sum_{j<l}\ind_{\{X_i(j)\in N_J(v)\}}
 \le w_0+l h_{w_0}+AL_*\sum_{p<l}R_{i,p}+o(d).
\end{equation}

The number of distinct vertices of $S$ visited by time $l$ is at most
one plus the number of actual moves \emph{from} $S$ before $l$.
At time $j$ a move has conditional probability at most
$Kd q_j\le K/(\rho A)$. The one-step version of the same martingale
argument, multiplying by the indicator that the $k$th target $v$ is
registered and $X_i(j)\in N_J(v)$, bounds the number of such departures
by $K/(\rho A)$ times the occupation sum plus $o(d)$ simultaneously
for all registered targets and prefixes, with another $o(N)$ tokens
exceptional in expectation. Registration includes the first visit,
so no departure is omitted. Using \eqref{eg:eq:time}, dividing by $d$,
and then averaging, with $u_i(l)\le K$ for exceptional tokens, gives
\eqref{eg:eq:feedback} since $l\le\lceil Ad\rceil$.

\subsubsection*{Choosing the constants}

Substituting \eqref{eg:eq:disc} in \eqref{eg:eq:feedback} gives
\[
 u(l)\le \frac K\rho h_{w_0}+\frac{K L_*}\rho E_0
       +\frac{2K L_*}{\rho^2 Ad}\sum_{j<l} u(j)+o(1).
\]
If $y_l\le b_0+c_0\sum_{j<l}y_j$ for nonnegative $y_l$, induction
gives $y_l\le b_0(1+c_0)^l$. Thus for large $d$,
\begin{equation}\label{eg:eq:close}
 \max_{0\le l\le m}u(l)
 \le \left(\frac K\rho h_{w_0}+\frac{K L_*}\rho E_0+o(1)\right)
                \exp(3K L_*/\rho^2).
\end{equation}

First take $\rho$ with $2\rho K<\tau/4$. The constants $a,b,L_*$
can be fixed now, using the summability of the exponential and the
requirement $(w_0/A)\zeta\le1$. Choose $\ell$ sufficiently large to
make $a e^{-b\ell}$ sufficiently small in \eqref{eg:eq:close}. Then
choose $\delta$ small and $A,C_0$ large, so that the terms in
\eqref{eg:eq:zeta}, $E_0,E_1$ independent of $M$ are sufficiently small.
Next choose $\alpha$ for \eqref{eg:eq:reverse}. For every fixed $R_0$
choose $M$ large enough for that bound and all remaining terms in
\eqref{eg:eq:zeta}, $E_0,E_1$. More explicitly, these successive choices
can ensure $(w_0/A)\zeta\le1$, $E_1<\tau/4$ and that the right hand
side of \eqref{eg:eq:close} is at most $\rho\tau/32$ for all sufficiently
large $d$. The factor multiplying the parentheses in \eqref{eg:eq:close}
was fixed before choosing $\ell$. Equation \eqref{eg:eq:lenloss} gives
\eqref{eg:eq:total}, and \eqref{eg:eq:reverse} gives
\eqref{eg:eq:occupation}. This completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{eg:thm:main}}\label{eg:sec:proof}

\begin{proof}
We may assume $0<\eps<1$. Fix $\tau=\eps/100$. Let $G$ have order
$n$ and average degree $d$, and suppose $\ell(G)<(1-\eps)d$.
Every induced subgraph on a set $S$ has at most $2d|S|$ edges.
Otherwise successively deleting vertices of degree less than $2d$
leaves a nonempty graph of minimum degree at least $2d$. At an
endpoint of a rainbow path of length $t<d$, at most $t$ incident
edges lead to previously visited vertices and at most $t$ have a
used colour. Greedy extension contradicts our assumption.

\paragraph{Separating the degree ranges.}
Choose an integer $s>1/\tau$. Starting with $K_1=2$, choose a
strictly increasing sequence $K_1,\ldots,K_{s+1}$ as follows.
For $K=K_i$ take $C_0,\alpha$ from Lemma~\ref{eg:lem:exchange} with
parameters $K,\tau$. Next choose a sufficiently large $R_0$ for
Lemma~\ref{eg:lem:ext} with $K,\tau,\alpha$, and then choose $M$ for
Lemma~\ref{eg:lem:exchange} with this $R_0$. Take $D=K_{i+1}$ so
large that $(M+2)/D<\tau$. This is a finite sequence of choices,
all made before the lower bound on $d$ is set.

The sum of the degrees of vertices in some interval
$[K_i d,K_{i+1}d)$ is at most $\tau nd$. Fix this index and use
its constants. Discard these vertices, take $L$ to consist of the
vertices of original degree less than $Kd$, and let $H$ consist of
those of original degree at least $Dd$. We have $|H|\le n/D$.
Remove all edges induced by $H$, at a cost of at most $2nd/D$.
The graph left has at least $nd/2-\tau nd-2nd/D$ edges.

\paragraph{Extracting the rectangles.}
In the bipartite graph between $L$ and $H$, whenever a set
$B_i\subseteq H$ of size at most $Kd$ has at least $\lceil R_0d\rceil$
low vertices with at least $\alpha d$ remaining neighbours in $B_i$,
choose exactly $\lceil R_0d\rceil$ such vertices as $A_i$.
Take all remaining edges of $A_i\times B_i$ as the next rectangle
and remove them from the bipartite graph. Repeat until no choice
exists. Write $R$ for the union of the rectangles. They satisfy
Lemma~\ref{eg:lem:ext}, and the residual bipartite graph satisfies
\eqref{eg:eq:badsparse}, a property inherited by all its subgraphs.

Apply Lemma~\ref{eg:lem:ext} and fix its $H_0,Z,b_x,Y_x$. On the graph
outside $R$ remove the edges meeting $H_0$ or in colours from $Z$.
Denote the remaining graph on $L$ by $J_0$ and its remaining
low--high bipartite graph by $C_0'$. We have
\begin{equation}\label{eg:eq:budget}
 e(J_0)+e(C_0')+\sum_{x\in L}b_x
        \ge nd/2-3\tau nd-2nd/D.
\end{equation}
All paths in their union with a low endpoint avoid the two reserves.
For the extensions we retain the full original rectangles, also on
low vertices that may be removed in the next step.

\paragraph{Maximisation over low vertices.}
For $U\subseteq L$ put $D_h(U)=d_{C_0'}(h,U)$ and maximise
\[
 \Phi(U)=e_{J_0}(U)+\sum_{h\in H}(D_h(U)-Md)_+
          +\sum_{x\in U}b_x-\frac{(1-12\tau)d}{2}|U|.
\]
Using \eqref{eg:eq:budget}, $|H|\le n/D$ and $(M+2)/D<\tau$ gives
$\Phi(L)>0$. Fix a maximiser $U$, of size $N\ge1$. Set
$J=J_0[U]$ and keep in $C_0'$ just the edges from $U$ to
$H'=\{h:D_h(U)>Md\}$, giving a graph $C$. Write $c(u)=d_C(u)$.
For $S\subseteq U$, use $\Phi(U)\ge\Phi(U\setminus S)$ and
\[
 (z-Md)_+-(z-a-Md)_+\le a\,\ind_{\{z>Md\}}\qquad(0\le a\le z).
\]
We obtain
\begin{equation}\label{eg:eq:maxset}
 e_J(S)+\partial_J S+\sum_{x\in S}(c(x)+b_x)
                \ge\frac{(1-12\tau)d}{2}|S|.
\end{equation}

If \eqref{eg:eq:expand} fails, take a witnessing set $S$ of size at
most $C_0d$. Then
\[
              2e_J(S)+2\sum_{x\in S} b_x\ge(1-14\tau)d|S|.
\]
Apply Lemma~\ref{eg:lem:dense} on $J[S]$ with $w(x)=2b_x$. Its path
$P$ ends at a vertex $x$ with $e(P)+2b_x\ge(1-15\tau)d$.
It has no high vertices, so \eqref{eg:eq:clean} holds. By
Lemma~\ref{eg:lem:ext} we obtain a rainbow path of length at least
$(1-23\tau)d$, a contradiction.

Otherwise Lemma~\ref{eg:lem:exchange} applies to $J,C$ on $U,H'$.
For the path $P_x$ ending at a fixed $x$ apply \eqref{eg:eq:occupation}
with each of the prescribed sets $B'=N_R(y)\cap H'$ for $y\in Y_x$.
Each set has size at most $Kd$. Hence the probability that
\eqref{eg:eq:clean} fails for $P_x$ is at most
$|Y_x|e^{-d}=o(1)$ uniformly in $x$. Call an endpoint good if the
condition holds. Since $b_x\le Kd$, we have
\begin{align*}
 \E\sum_{x\in U}\big(e(P_x)+2b_x\ind_{\{x\ {\rm good}\}}\big)
 &\ge 2e(J)+2e(C)+2\sum_{x\in U}b_x-\tau Nd-o(Nd)\\
 &\ge (1-13\tau)Nd-o(Nd),
\end{align*}
where we used \eqref{eg:eq:maxset} with $S=U$.
For large $d$ some outcome and some $x$ have summand at least
$(1-14\tau)d$. At a bad endpoint this is already the path length.
At a good endpoint Lemma~\ref{eg:lem:ext} gives a rainbow path of length
at least $(1-22\tau)d$. Both conclusions contradict the assumption
on $\ell(G)$.
\end{proof}

\clearpage
\section{Schrijver's conjecture for large degrees}\label{sch:chapter}

\subsection{The exact bound for a palette of size \texorpdfstring{$d$}{d}}
Theorem~\ref{eg:thm:main} places no restriction on the number of
colours. We now consider a $d$-regular graph in which every vertex
sees the same $d$ colours. Schrijver asked whether one can always
find a rainbow path missing at most one of them
\cite[Section~1]{BFMPY} (see also~\cite{Schrijver}). In this setting
each colour class is a perfect matching. We use this additional
structure to prove the following exact bound.

\begin{theorem}\label{sch:thm:main}
For every sufficiently large integer $d$, every nonempty finite simple
$d$-regular graph properly edge-coloured with exactly $d$ colours has
a rainbow path of length $d-1$.
\end{theorem}

For sharpness, on the complete graph with vertex set $\mathbb F_2^r$,
$r\ge 2$, give $xy$ the colour $x+y$. Each vertex sees all $d=2^r-1$
nonzero vectors. Their sum is zero, whereas the sum on a path of
positive length is the nonzero sum of its two endpoints. This is the
standard example of Maamoun and Meyniel~\cite{MM}.

\subsubsection{Notation and strategy}
We fix a graph $G$ as in Theorem~\ref{sch:thm:main} and use the palette
$[d]=\{1,\ldots,d\}$. We may pass to a connected component.
Each colour $c$ gives a perfect matching, with associated involution
$f_c$ sending a vertex to its mate. Write $xw$ for the result of
applying the letters of a word $w$ to $x$ from left to right, and
$N_D(x)=\{f_c(x):c\in D\}$. We write $N(x)=N_{[d]}(x)$.
Every word induces a permutation. Moreover, $c\mapsto f_c(x)$
is injective for fixed $x$. Thus, in a word with a prescribed start
and finish, fixing all letters except one determines the remaining
letter in at most one way. We use this \emph{one-position observation}
also for subwords.

Extending the convention for disjoint sets in Section~\ref{eg:chapter},
for arbitrary vertex sets $S,T$ we let $e(S,T)$ count ordered adjacent pairs in
$S\times T$. A palette subscript restricts the edges counted.
The symbol $m_c(S)$ counts vertices of $S$ matched inside $S$ in
colour $c$, twice the number of such edges. Write $(s)_j$ for the
falling factorial. All asymptotics in this section refer
to $d\to\infty$. An event holds with high probability if its
probability is $1-o(1)$. All constants in powers of logarithms are
fixed independently of $d$.

In Section~\ref{sch:sec:fast} a small-set expansion hypothesis gives a
short walk with very small point probabilities. A random order of
the colours then works after two modifications, one to prevent short
returns and one to handle the last few colours. The use of a
separated final set of colours is inspired by the argument of Kuang
and Wang~\cite[Section~5]{KW} for Cayley digraphs. We give the
estimates for matching permutations directly.

If expansion fails, Section~\ref{sch:sec:base} extracts a subgraph of
polynomial order with quantitative expansion and almost complete
colour classes. We leave enough vertices free to join paths, first
using one family of colours and then reusing its unspent colours
as the next family of paths. Section~\ref{sch:sec:absorb} handles a
small arbitrary remainder by extending both ends of a path in a
random vertex set. Section~\ref{sch:sec:sampling} proves spectral
estimates that survive the deletion of previously used vertices and
colours. Section~\ref{sch:sec:assembly} arranges the choices in their
required order and completes the proof.

\subsection{When small sets expand}\label{sch:sec:fast}

\begin{proposition}\label{sch:prop:fast}
Fix $B>0$ and put $\xi=(\log d)^{-B}$. Suppose that
\begin{equation}\label{sch:eq:fast}
 e(S,V(G)\setminus S)\ge \xi d|S|
 \qquad(1\le |S|\le d^5).
\end{equation}
Then $G$ has a rainbow path of length $d-1$ for all sufficiently large $d$.
\end{proposition}

\subsubsection{A walk bound}
Let $P$ be the transition matrix of simple random walk and let
$Q=P^2$. For $1\le |S|\le d^5/3$, put $p_z=|N(z)\cap S|/d$,
$T=\{z:p_z\ge 1/2\}$ and $U=S\cup T$. Since $\sum_z p_z=|S|$,
we have $|U|\le 3|S|$. With complements in $V(G)$,
\[
 \xi d|S|\le e(U,U^c)
 \le e(S,T^c)+e(T,S^c)
 \le 2d\sum_z p_z(1-p_z)
 =2d\sum_{x\in S,\,y\notin S}Q_{xy}.
\]
Write $\mathcal E(f)=\langle f,(I-Q)f\rangle$ for counting measure.
Integrating the last cut bound over the level sets of $g^2$ for
$g\ge 0$ supported on at most $d^5/3$ vertices gives
\[
 \xi\|g\|_2^2
 \le\sum_{x,y} Q_{xy}|g_x^2-g_y^2|
 \le 2\|g\|_2\sqrt{2\mathcal E(g)}.
\]
The last inequality follows by Cauchy--Schwarz on $g_x-g_y$ and
$g_x+g_y$. For $f=Q^j\ind_{\{x\}}$ set $g=(f-3d^{-5})_+$.
Then $g$ has the required support, $\|f-g\|_2^2\le 3d^{-5}$, and
$\mathcal E(g)\le\mathcal E(f)$ by contraction of differences.
Whenever $\|f\|_2^2>12d^{-5}$ this yields
$\mathcal E(f)\ge \xi^2\|f\|_2^2/32$.
Since $Q$ has spectrum in $[0,1]$,
$\|Qf\|_2^2\le\|f\|_2^2-\mathcal E(f)$. Thus for
$j_0=\lceil 200\xi^{-2}\log d\rceil$ we have
$\|Q^{j_0}\ind_{\{x\}}\|_2^2\le 12d^{-5}$.
Taking inner products gives
\begin{equation}\label{sch:eq:heat}
 \max_{x,y}(P^{m_0})_{xy}\le 12d^{-5},
 \qquad m_0=4j_0.
\end{equation}
This argument includes the bipartite case.

\subsubsection{Random subpalettes}
Put
\[
 m=2000m_0,\qquad h=\lceil d^{1/20}\rceil,\qquad
 k=\lceil d^{1/10}\rceil,\qquad q=\lfloor d^{1/100}\rfloor.
\]
Call $(x,D)$ good if a uniformly ordered sample of $m$ distinct
letters of $D$ starting at $x$ ends at each vertex with probability
at most $d^{-4}$. For fixed $x$ and a uniform $s$-subset $D$ of
$[d]$, $h\le s\le d$, we claim
\begin{equation}\label{sch:eq:good}
 \PP((x,D)\text{ is not good})\le \exp(-q).
\end{equation}
Indeed, fix a target $y$ and let $W$ count such words ending at $y$.
If $r\le 1000$ positions in an $m$-letter word are prescribed, a run
of at least $m_0$ free positions remains. Fill the other positions
first. The suffix beyond the run is a permutation, so by
\eqref{sch:eq:heat} at most $12d^{m-r-5}$ completions are possible,
even allowing repetitions. For larger $r$ use $d^{m-r}$.

Expand $\E W^q$ over ordered lists of $q$ words. A list using $u$
distinct letters has inclusion probability at most $(s/d)^u$.
For each word, if $r$ of its letters have appeared in preceding
words, prescribing their positions and labels costs at most
$(m^2q)^r$ choices. Its other $m-r$ letters contribute the factor
$(s/d)^{m-r}$. Hence, with $\alpha=m^2q/s\le d^{-0.04+o(1)}$,
\[
 \E W^q\le
 \left[12s^m d^{-5}
 \left(\sum_{r=0}^{1000}\alpha^r+
       d^5\sum_{r=1001}^m\alpha^r\right)\right]^q.
\]
As $(s)_m\ge s^m/2$, the probability that $W>(s)_m d^{-4}$ is
at most $(26/d)^q$. At most $d^m$ targets are reachable from $x$.
This proves \eqref{sch:eq:good} uniformly in the order of the graph.

\subsubsection{An order of the colours}
Under a reference law $\PP_0$, take a uniform vertex $x_0$ and,
independently, a uniform permutation $\pi$ of $[d]$. The first $k$
letters form an ordered list with set $J$. Use the next $b=d-k-h$
letters in order for a main walk $P_*$ from $x_0$, writing $x_i$
for its position at time $i$. On step $i$ there are $s_i=d-k-i+1$
remaining letters outside $J$. Let $B_i$ be those among them sending
$x_{i-1}$ into the last $m$ main vertices, including the current one
(or all available vertices of the prefix if shorter). Thus $|B_i|\le m$.

For the filtration generated by $x_0$ and the first $k+i$ letters,
\[
 L_i=\prod_{\ell=1}^i
 \frac{s_\ell\ind_{\{\pi_{k+\ell}\notin B_\ell\}}}
      {s_\ell-|B_\ell|}
\]
is a mean-one martingale with $L_0=1$. Use the law
$d\PP=L_b\,d\PP_0$. This chooses each main letter uniformly among
permitted choices and leaves the joint law of $x_0$ and the ordered
first $k$ letters unchanged. Given $x_0$, the set $J$ and the entire
order outside $J$, the ordering of $J$ remains uniform because
$L_b$ ignores it. We will use
\begin{equation}\label{sch:eq:density}
 L_b\le \exp(O(m\log d)),\qquad
 L_{i+m}\le (1-m/h)^{-m} L_i\le 2L_i
 \quad(0\le i\le b-m).
\end{equation}

Sort the $h$ unused letters outside $J$ in a fixed order
$a_1,\ldots,a_h$. Split the ordered list of $J$ into $h$ consecutive
blocks $B'_1,\ldots,B'_h$ of length $m$, followed by a list of length
$K=k-mh\sim k$. From $x_b$ follow the tail
\[
 T=B'_1 a_1 B'_2 a_2\cdots B'_h a_h.
\]
From $x_0$ follow a second walk $Z$ with the first $K-1$ letters of
the final list. Following $Z$ in reverse, then $P_*$ and $T$, uses
$d-1$ distinct colours.

\subsubsection{Exposure and collisions}\label{sch:sec:exposure}
Check goodness at the beginning of each $m$-step main window with
its remaining non-$J$ palette and at the beginning of each tail
block with its remaining $J$ palette. Under $\PP_0$, conditional on
all labels, each start is uniform, since a fixed word acts by a
permutation on the uniform root. Thus the start is independent of
the labels. Each palette is marginally a uniform subset of size at
least $h$. By \eqref{sch:eq:good} and \eqref{sch:eq:density}, the probability
under $\PP$ that some check fails is at most
$2d\exp(O(m\log d)-q)=o(1)$. Below, for each bound involving a check,
we intersect the collision with that particular check passing.
We never condition on the success of all checks.

For $i\ge m$ expose the ordered $J$, the root and the main history
through $i-m$. This reveals $Z$ and every earlier main target through
$i-m$. The conditional likelihood of the next $m$ steps relative to
uniform sampling is at most two by the martingale property and
\eqref{sch:eq:density}. At a good start, the chance of hitting any one
of these targets at step $i$ is at most $2d^{-4}$. Shorter main
returns are excluded by the rule defining $B_i$.

For a tail position with a completed block, use the last completed
block. Expose the main walk, the root, the set $J$, earlier blocks,
and the part after the chosen block up to the position in question.
This last part uses at most $m$ additional $J$-slots. If the remaining
$J$ palette at the chosen start had size $s$, the chosen block is
uniform except for excluding those additional labels. Its likelihood
relative to sampling from the full $s$ labels is at most
$(s)_m/(s-m)_m\le 2$, since $s\ge K$. The exposed suffix is a
permutation. Thus a target at or before the block start on $P_*T$
again costs at most $2d^{-4}$ at a good start.

For the first $m-1$ tail positions expose only the root, the ordered
$J$ and the main prefix through $b-m$. In particular the final
non-$J$ palette and the sorted $a_i$ are still hidden. The tail
prefix in question is already known as a word, so the last main
window gives the same bound for targets through $b-m$. All remaining
returns on $P_*T$ ending in $T$ have distance at most $2m$.
For these expose the main walk and $J$ as a set. A returning interval
must contain a $J$-slot, since otherwise it can only be a single
$a_i$ if it ends in the tail. Fix the other $mh-1$ tail slots of
$J$, leaving the order used by $Z$ hidden. At least $K+1$ choices
are equiprobable for the slot, and at most one closes the interval.
All bounds so far cost $O(d^{-2}+hm^2/K)$ in total.

Internal collisions of $Z$ cost $O(K^2/d)$, by its marginal uniform
ordering and the one-position observation on each interval.
It remains to exclude hits by positive times of $Z$ on $T$ and
the first $m$ main vertices, including the root. Reveal $x_0$, the
set $J$, the main walk and $T$. The remaining set $D_0$ of $K$
letters has uniform order. The target set $F$ of size at most
$u=O(mh)$ can depend on $D_0$. For the endpoint law
$\nu_{j,x,D}$ of $j$ letters sampled in order without replacement
from $D$ starting at $x$, use the pointwise bound
\[
 \nu_{j,x_0,D_0}(F)\le \sqrt{u}\,\|\nu_{j,x_0,D_0}\|_2
\]
\emph{before} averaging. Marginally $D_0$ is uniform and independent
of $x_0$. For a uniform $K$-set $D$ and each fixed $x$,
\[
 \E_D\|\nu_{j,x,D}\|_2^2
 \le \binom Kj^{-1}+\frac1{d-K+1}.
\]
Indeed, number the random set uniformly and take two independent
ordered samples of indices. The index sets coincide with probability
$\binom Kj^{-1}$. Otherwise leave a label unique to one sample
unexposed and fix all other labels. At most one value makes the
endpoints agree. As $\sum_{j=1}^{K-1}\binom Kj^{-1/2}=O(K^{-1/2})$
(by separating $j=1,2,K-2,K-1$), the cost is
\[
 O\big(\sqrt{mh/K}+K\sqrt{mh/d}\big)=o(1).
\]
All collision probabilities together tend to zero. This proves
Proposition~\ref{sch:prop:fast}.

\subsection{Extending both ends}\label{sch:sec:absorb}

\begin{lemma}\label{sch:lem:absorb}
Fix constants $c_0,C>0$. Let $Q\subseteq V(G)$ have size at most
$d/(\log d)^{30}$ and let $D\subseteq[d]$ have size at least $c_0d$.
Choose a uniform $t$-subset $U$ of $D$, where
$t=\lfloor d^{1/100}\rfloor$. Independently choose each vertex of
$V(G)\setminus Q$ for $W$ with probability $p$, independently across
vertices, where $(\log d)^{-C}\le p\le 1/2$.
Prescribe at most $d^C$ ordered pairs $(x,z)$ of distinct vertices,
which may belong to $Q$.

With high probability, for every prescribed pair and every
$R\subseteq[d]\setminus U$ with $|R|\le t^{1/10}$ there are two
vertex-disjoint paths starting at $x,z$, with every new vertex in
$W$, whose edges together use each colour of $U\cup R$ exactly
once except for one omitted colour of $U$.
\end{lemma}

\subsubsection{Words on two arms}
Fix $x,z$ and a set $R$ of size $r\le t^{1/10}$, conditioning the
choice of $U$ on $U\cap R=\varnothing$. The conditional law is uniform
on $t$-subsets of $D\setminus R$. The estimates below will allow the
union bound over all these choices. Set
\[
 \delta=(\log d)^{-2},\quad \eta=(\log d)^{-12},\quad
 L=\lceil(\log d)^6\rceil,\quad h_0=20,\quad
 a=\lfloor(t-1)/2\rfloor,\quad b=t-1-a.
\]
Use a uniform permutation of $D\setminus R$ in $a$ slots on arm $A$,
$b$ slots on arm $B$, one discard slot and the remaining dummy slots.
The first three classes give $U$. When $U$ is fixed, we equivalently
permute it uniformly in the $t$ non-dummy slots. The arms start at
$x$ and $z$. Each round on an arm uses one slot of that arm.
On $A$, after the slot at round $h_0+10j$ insert the $j$th colour
in a fixed order of $R$, $1\le j\le r$. All insertions occur before
round $t/4$ for large $d$. A round has one or two new positions.
Round zero denotes the root.

We describe a change of measure that avoids $Q$ while the pool of
unused colours is large. At round $l$ of a given arm, let $s_l$ be
the number of remaining slots on that arm including the current one,
$I_l$ their set of labels, and $u_l$ the current label. Let $F_l$
be the set of all $c\in[d]$ for which the round with label $c$,
including its possible insertion, visits $Q$ at a new position.
It depends only on the preceding word of this arm. It has size at
most $2|Q|$ by injectivity. Arm indices on these symbols are implicit.

For a pair of prefix lengths $(i,j)$ let $i_A=i$, $i_B=j$. On full
permutations use the density
\begin{equation}\label{sch:eq:weight}
 w_{i,j}=\prod_{\gamma\in\{A,B\}}
 \prod_{\substack{l\le i_\gamma\\s_l>L}}
 \frac{s_l\ind_{\{u_l\notin F_l\}}}
 {\max\{(1-\delta)s_l,\ s_l-|F_l\cap I_l|\}} .
\end{equation}
Write $\mu_{i,j}$ for its projection on the two ordered prefixes,
specifying when $U$ is held fixed. We use the term \emph{mass}
for these possibly defective probabilities. Conditional on the
unordered allocation of labels to the arms, the discard and the
dummies, the formula has a sequential meaning. For $s_l>L$, if
$g=s_l-|F_l\cap I_l|$, choose each permissible label with probability
$1/\max\{(1-\delta)s_l,g\}$. The missing probability terminates the
process. For $s_l\le L$ keep the uniform rule and check avoidance
separately. Conditional on the allocation the two processes are
independent. In particular, projecting any longer prefix measure to
shorter prefixes gives a measure dominated by the corresponding
shorter prefix measure. This remains true after averaging over
allocations. We use this domination without conditioning on future
survival. A single-arm measure means that the other prefix has
length zero.

\subsubsection{Exchange of hidden labels}\label{sch:sec:exchange}
Call an exposed prefix \emph{guarded} if for each arm, in each
interval of $m\ge L$ exposed rounds on that arm and for every
$c\in[d]$, the number of rounds $l$ with $c\in F_l$ is at most
$\delta m$. This is a property of the visible words.

Fix a guarded prefix of positive mass. Look at the law on completions
obtained by weighting with precisely $w_{i,j}$ and normalizing over
completions of this prefix. Until $U$ is fixed all hidden slots,
including dummies, are available. After fixing $U$, use only hidden
non-dummy slots. Transpose two available labels $c,c'$. All previous
words, sets $F_l$, and numerators in \eqref{sch:eq:weight} are unchanged.
For each denominator its absolute change is at most
$\ind_{\{c\in F_l\}}+\ind_{\{c'\in F_l\}}$. Consequently the absolute
change in log weight is bounded by
\begin{equation}\label{sch:eq:exchange}
 \sum_{\gamma\in\{A,B\}}
 \sum_{\substack{l\le i_\gamma\\s_l>L}}
 \frac{\ind_{\{c\in F_l\}}+\ind_{\{c'\in F_l\}}}{(1-\delta)s_l}
 =O(\delta\log t+L/t).
\end{equation}
Indeed split the $s_l$ into intervals $(2^uL,2^{u+1}L]$.
A piece of length at least $L$ contributes $O(\delta)$.
A shorter piece can be enlarged to $L$ exposed rounds to bound
the numerator sum if that many are exposed. If the entire history
is shorter than $L$, all its $s_l$ are of order $t$.
This verifies \eqref{sch:eq:exchange} even for an exchange between
different arms with both prefixes exposed.

Let $\rho=\exp(C_1(\delta\log t+L/t))=1+o(1)$, with a sufficiently
large absolute constant $C_1$. If $n$ slots are available, the
probability of any specified label at a specified slot is at most
$\rho/n$. Indeed transposition gives a bijection of completions
with one prescribed value to completions with any other value,
with weights in ratio at most $\rho$. The same reasoning applies
after fixing additional hidden values, using the \emph{same} past
weight. Thus prescribing $k$ distinct values at $k$ specified
hidden slots costs at most $\rho^k/(n)_k$.

In particular, for a prescribed extension by $k$ rounds in total
along the arms, its longer-prefix mass divided by the given
prefix mass is at most
\begin{equation}\label{sch:eq:extension}
 \frac{(\rho/(1-\delta))^k}{(n)_k}.
\end{equation}
This follows by bounding the $k$ new factors pointwise. If all
new rounds have $s_l\le L$, the numerator can be replaced by
$\rho^k$. The estimate only needs the initial prefix to be guarded.
For fixed $U$, $n=t-i-j$. In a single-arm measure $n\ge t/2$,
so for bounded $k$ we can use $(3/t)^k$ for large $d$.

\subsubsection{Typical remaining palettes}
We first work \emph{before} fixing $U$. Consider a guarded
single-arm prefix with current vertex $v$ and at least one round
left. Let $T$ consist of the labels of all non-dummy slots still
hidden. Its size is at least $t/2$. We impose two requirements.
\begin{enumerate}
\item\label{sch:it:taboo}
At most $\eta |T|$ letters of $T$ make the next round visit $Q$.
Also, for each $c\in[d]$, at most $\eta |T|$ letters of $T$ in the
next round make $c$ forbidden in the round immediately following it,
when that round exists.
\item\label{sch:it:exception}
There is $E\subseteq T$, $|E|\le t^{1/5}$, with the following property.
For two words of the same length $3$ or $h_0$, each with distinct
letters of $T$, if they have equal endpoints from $v$, the symmetric
difference of their letter sets lies in $E$.
\end{enumerate}
For the first requirement each of the at most $d+1$ bad sets in
the large palette has size at most $2|Q|$. Indeed, the endpoint
of the next round is injective in its letter, and applying a fixed
$c$ and a possible fixed insertion preserves injectivity.
The available slots including dummies number at least $c_0d/2$.
By the hidden-slot estimate with $k=\lceil\eta |T|\rceil$, failure
has conditional probability at most
\[
 (d+1)\binom{|T|}{k}\frac{\rho^k(2|Q|)^k}{(n)_k}
 \le (d+1)\left(\frac{O((\log d)^{-30})}{\eta}\right)^k.
\]

For the second requirement start with $E=\varnothing$. Whenever
a pair violates the conclusion, add all its letters to $E$.
If no such $E$ of the required size exists, this gives at least
$J_0=\lfloor t^{1/5}/40\rfloor$ successive pairs. In each pair
some slot in the symmetric difference has not occurred in earlier
pairs. There are at most $2t^{40}$ ordered slot patterns per pair.
Fix the entire sequence of patterns. Expose its labels successively,
leaving one such new slot last in each pair. The equality of endpoints
determines this label in at most one way by the one-position
observation, since it occurs in just one of the words, there only
once. Even conditional on all values just fixed, the past weight
is unchanged as a formula and the remaining number of slots is
$\Omega(d)$. The exchange bound therefore gives failure probability
at most
\[
 (O(t^{40}/d))^{J_0}=\exp(-\Omega(t^{1/5}\log d)).
\]
Here the patterns are enumerated in advance, so the conditioning
need only fix actual labels. For later use, at a prefix satisfying
the second requirement, at most
\begin{equation}\label{sch:eq:triple}
 M_0=6(3+t^{1/5})^3=O(t^{3/5})
\end{equation}
ordered triples of distinct letters of $T$ reach a given target.
Indeed, all letters must lie in the union of $E$ and one solution.
Among words avoiding $E$, the support of a solution is unique
at either of the two lengths.

For fixed $U$, both requirements are visible at a single-arm prefix,
because $T$ is then $U$ minus the letters already used from it on
that arm. Choose $E$ deterministically whenever possible.
Let $b(U)$ be the sum over both arms and all single-arm prefix
lengths with a round left of the masses of guarded prefixes failing
either requirement, under the corresponding fixed-$U$ measures.
Averaging the unnormalised masses over $U$ gives exactly the
large-palette computations above. We obtain, for some $c_2>0$,
\[
 \E_U b(U)\le \exp(-c_2 t^{1/5}\log d).
\]
By Markov's inequality the same bound with $c_2/2$ holds for $b(U)$
except with probability at most $\exp(-c_2 t^{1/5}\log d/2)$.
The estimate was conditional on $U\cap R=\varnothing$, so it also
bounds the unconditional probability of disjointness and failure.
There are only $d^{O(t^{1/10})}$ choices of $R$ and prescribed
pairs combined. Henceforth fix a $U$ for which this small-mass
conclusion holds for every relevant choice.

\subsubsection{Avoidance and returns on one arm}
Call a prefix regular if the guard and both requirements hold
throughout its history on each arm considered separately, omitting
the requirements at the final round. We bound losses by first
failures, always using the original prefix masses. In particular
we do not restrict the completion space in \eqref{sch:eq:extension}
by requiring future regularity.

On a single arm, whether $c\in F_l$ is known after round $l-1$.
For $l\ge 2$ the mass of this event from a regular prefix through
$l-2$, relative to its mass, is at most $3\eta$ by
requirement~\ref{sch:it:taboo} and \eqref{sch:eq:extension} with $k=1$.
For an interval of $m\ge L$ rounds witnessing a first guard failure
for $c$, discard the possible first round of the arm. At least
$k_m=\lceil\delta m/2\rceil$ other indices witness $c\in F_l$.
For any specified such indices in increasing order the tests are
made on distinct transitions $l-1$, with regular prefixes before
them. Successive summation and projection domination give the
bound $(3\eta)^{k_m}$ even for consecutive tests. Summing over
colours and intervals costs at most
\[
 dt^2\max_{L\le m\le t}\binom{m}{k_m}(3\eta)^{k_m}
 \le dt^2\left(\frac{6e\eta}{\delta}\right)^{\delta L/2}=o(1).
\]
Failure of a palette requirement while guarded costs at most
$b(U)$. In a regular prefix before a round with $s_l>L$, lost
mass in the sequential rule requires more than $\delta s_l$
forbidden labels in its own remaining slots. With
$k=\lceil\delta s_l\rceil$ and $n=|T|$, the hidden-slot bound
makes its relative mass at most
\[
 \binom{s_l}{k}\frac{\rho^k(\eta n)^k}{(n)_k}
 \le (O(\eta/\delta))^k .
\]
Summing over these rounds gives $o(1)$. The last $L$ rounds
visit $Q$ with total regular mass at most $3L\eta=o(1)$.
These estimates control also the loss for two arms, since the
sequential construction conditional on the initial allocation
realises the prefix measures as survival masses.

Here and below a bound on a future hit from a prefix refers to
the mass of extensions divided by the prefix mass. From a regular
single-arm prefix through round $i-5$, the relative mass of regular
extensions in which a specified new position of round $i$ hits a
target known at the prefix is
\begin{equation}\label{sch:eq:five}
 O(t^2M_0)(3/t)^5=O(t^{-12/5}).
\end{equation}
To see this, the last five slot letters up to the position contain
a consecutive triple uninterrupted by an insertion. There is at
most one insertion, which splits five slots into two runs if it
occurs internally. Enumerate the two slot letters outside the
triple. The start of the triple is then fixed, and the required
end is fixed by inverting the suffix. The start of the triple may be later
than round $i-5$. For each enumerated initial part,
test the single-arm prefix at that start. Discard it if irregular.
Otherwise \eqref{sch:eq:triple} applies there, with the palette obtained
by deleting the slot letters up to that start. Ignoring further
restrictions on the triple only increases its count. We apply the
mass bound for all five slots at the original prefix. This argument
also works with the other arm exposed, using the single-arm test for
the count and the two-arm bound \eqref{sch:eq:extension} for the mass.

For two positions at least five rounds apart on an arm, the earlier
one is known before the last five rounds, so \eqref{sch:eq:five} gives
total cost $O(t^2t^{-12/5})=o(1)$. For gaps of one to four rounds
with no insertion in the intervening word, one or two steps cannot
return in a simple graph with distinct colours. For three or four
steps the triple count, with at most one extra slot to enumerate,
gives $O(M_0/t^3)$ per pair. If an insertion occurs in the intervening
word for such a short gap, there are $O(r)$ pairs. Expose through
the round of the first position, so that any remaining fixed
insertion in that round is known. For a gap $k$ between 1 and 4
enumerate $k-1$ of the next $k$ slots. The last slot is determined
in at most one way. This costs $O(1/t)$ by \eqref{sch:eq:extension}.
Two positions in the same round are adjacent. Thus all internal
return losses are $o(1)$.

We impose one additional restriction on each arm. For every window
of $3$ or $h_0$ rounds ending in the last $\lceil 2t^{7/10}\rceil$
rounds, its slot letters must avoid the exceptional set $E$ at its
own starting prefix. There are no insertions in these windows.
For each window the hidden-slot bound at the single-arm prefix
and the bounded new factors give cost $O(t^{1/5}/t)$ by a union
bound on its slots. The total is $O(t^{-1/10})$. All single-arm
losses just bounded transfer to the joint measure by projection.

\subsubsection{Intersections between the arms}\label{sch:sec:cross}
Index the two rounds under consideration by $i,j$, including
round zero, and put $\ell=t-i-j$. Since
$(a-i)+(b-j)=\ell-1$, there are at most $\ell$ such round pairs
for each $\ell\ge1$, each giving at most four position pairs.
In all bounds we count only prefixes passing the preceding
restrictions. In particular, a target on one arm can be exposed
by revealing that arm up to the round of the target.

If $i,j<5$, both roots are distinct and every other equality
costs $O(1/t)$ by enumerating all but one of the bounded number of
slots in \eqref{sch:eq:extension} from the empty prefixes. Otherwise,
for $\ell\ge t^{7/10}$, keep the last five rounds of a prefix of
length at least five unexposed. At the shortened pair of prefixes
there are $\ell+5$ hidden slots. The count in \eqref{sch:eq:five} now
has $O(\ell^2)$ choices outside the triple. The mass per pair is
$O(M_0/\ell^3)$ by \eqref{sch:eq:extension}, so summation gives
$O(M_0/t^{7/10})=o(1)$.

For $L/2\le\ell<t^{7/10}$ both rounds are close to the ends.
Leave the final three slots through $i$ on arm $A$ unexposed.
They must avoid their starting exceptional set, so at most $3!$
orders can work, by requirement~\ref{sch:it:exception}. These rounds
have one position each. The sum is $O(\sum_{\ell\ge L/2}
\ell/\ell^3)=o(1)$. Finally if $\ell<L/2$, leave $h_0=20$
slots through $i$ on $A$ unexposed. All have $s_l\le L$,
so none has a new weight factor. Both target rounds now have
just one position. At most $20!$ orders work. With the discard
slot included the bound on the total mass is
\begin{equation}\label{sch:eq:end}
 \rho^{20}\sum_{\ell\ge1}\frac{\ell}{\binom{\ell+20}{20}}
 =\rho^{20}\frac{20}{19\cdot18}<0.06
\end{equation}
for sufficiently large $d$. Indeed
$\binom{\ell+20}{20}^{-1}=20\int_0^1 x^\ell(1-x)^{19}\,dx$.
In particular the loss when both arms approach exhaustion is
bounded away from one.

\subsubsection{Controlling overlap with another pair of arms}
Write $F$ for the set of new vertices of a surviving disjoint pair.
Include the identity as $f_0$, and impose
\begin{equation}\label{sch:eq:sparse}
 |F\cap f_c(N_U(y))|\le D_1=40000
 \quad\text{for every }y\in V(G),\quad 0\le c\le d.
\end{equation}
This costs $o(1)$, independently of $|V(G)|$. For a violation,
some arm has more than $D_1/2$ positions in the set concerned.
Let $w$ be its first such position. For some $u\in U$ we have
$y=f_u(f_c(w))$. There are $O(dt^2)$ choices for $c,u$, the arm,
the round and the position of $w$. Once the prefix through this
round is exposed the set in question is determined. Since each
round has at most two positions, we can select 400 further hit
rounds, with gaps at least five from one another and the first.
For each selected round the last five slots give $O(t^{-7/5})$
by \eqref{sch:eq:five} for a target set of size $t$ and at most two
positions. Summing successively over the intervening regular
prefixes by domination gives total cost at most
\[
 O(dt^2)t^{400}(O(t^{-7/5}))^{400}=o(1),
\]
since $d=O(t^{100})$.

Call the full pairs meeting all restrictions \emph{admissible}.
Their mass in $\mu_{a,b}$ is at least $1/2$ by the preceding bounds.
Normalize this restriction to a probability law. Fix an admissible
set $F$ and take a new pair under this law, with new set $F'$.
For one arm of the new pair let $I$ count its new positions in $F$
and let $H_i$ indicate that round $i$ has at least one hit.
From any regular single-arm prefix at $v$, the number of choices
of a slot label making the next round hit is bounded by
\[
 |N_U(v)\cap F|+|f_e(N_U(v))\cap F|\le 2D_1,
\]
where the second term is omitted unless the round inserts $e$.
This uses \eqref{sch:eq:sparse} for the fixed first set and holds for
\emph{every} current vertex. It gives relative mass at most $6D_1/t$
by the one-step estimate. For a gap of two, three or four rounds
use this bound at the last transition, summing over all regular
intermediate prefixes by domination. This handles insertions in
any of the intervening rounds as well. For gaps at least five,
\eqref{sch:eq:five} gives $O(t^{-7/5})$ since $|F|\le 2t$.

Thus for $0=i_0<i_1<\cdots<i_k$ the unnormalised single-arm mass
of admissible single-arm histories hitting at all these positive
indices is at most $\prod_{j=1}^k a_{i_j-i_{j-1}}$, where
\[
 a_l=\begin{cases}6D_1/t&1\le l\le 4,\\
 C_3t^{-7/5}&5\le l\le t,\end{cases}
 \qquad \sum_{l=1}^t a_l=O(t^{-2/5}).
\]
Here admissible single-arm histories need only obey the individual
restrictions. This product follows by removing the last requested
hit in turn. Each round has at most two new positions, so
\[
 p^{-2I}-1\le \prod_i(1+(p^{-4}-1)H_i)-1.
\]
Expansion and summation over positive gaps bound the integral of
the left side on these single-arm histories by
$\sum_{k\ge1}(p^{-4}\sum_l a_l)^k=O(p^{-4}t^{-2/5})$.
The normalized joint law projects to at most twice the original
single-arm measure on these histories. Applying this to the
nonnegative quantity $p^{-2I}-1$ and using Cauchy--Schwarz for
the two arms yields
\begin{equation}\label{sch:eq:overlap}
 \E[p^{-|F\cap F'|}-1]=O(p^{-4}t^{-2/5}).
\end{equation}

\subsubsection{Finding a pair in the sampled vertices}
Let $w_F$ be the normalized mass of pairs with new set $F$,
combining identical sets. All sets avoid $Q$ and have cardinality
$m=t-1+r$. For the independent vertex sample $W$ define
\[
 X=\sum_F w_F\ind_{\{F\subseteq W\}},\qquad
 \mu=\E X=p^m,\qquad
 \Delta=\sum_{F\cap F'\ne\varnothing}w_Fw_{F'}p^{|F\cup F'|},
\]
with ordered pairs including the diagonal. For two independent
sets from the normalized law, \eqref{sch:eq:overlap} and $p\le1/2$ give
\[
 \Delta/\mu^2\le 2\E[p^{-|F\cap F'|}-1]=O(p^{-4}t^{-2/5}).
\]

For completeness, the weighted Janson bound
$\PP(X=0)\le\exp(-\mu^2/(2\Delta))$ follows as follows.
Let $\psi(u)=\E e^{-uX}$, $u\ge0$. For fixed $F$ write $X=Y_F+Z_F$
according as the indexing sets meet $F$ or avoid $F$.
Conditional on $F\subseteq W$, the remaining variables are still
independent. Harris's inequality for the two decreasing functions
$e^{-uY_F},e^{-uZ_F}$, and independence of $Z_F$ from this
conditioning, give
\[
 \E[e^{-uX}\mid F\subseteq W]\ge
 \psi(u)\big(1-u\E[Y_F\mid F\subseteq W]\big).
\]
Indeed $\E e^{-uZ_F}\ge\psi(u)$, and a negative right side is
trivial. Multiplying by $w_Fp^m$ and summing gives
$-\psi'(u)\ge(\mu-u\Delta)\psi(u)$. Integrate to $u=\mu/\Delta$
and use $\PP(X=0)\le\psi(u)$.

The failure probability is therefore at most
$\exp(-\Omega(p^4t^{2/5}))$. This allows a union bound over
$d^{O(t^{1/10})}$ choices after fixing the good $U$ above.
This proves Lemma~\ref{sch:lem:absorb}.

\subsection{Extracting a subgraph when expansion fails}\label{sch:sec:base}

For a graph $H'$ with positive degrees let $\vol(S)$ denote the
sum of degrees of $S$ in $H'$. Its conductance is
\[
 \Phi(H')=\min_{\varnothing\ne S\subsetneq V(H')}
 \frac{e_{H'}(S,S^c)}{\min\{\vol(S),\vol(S^c)\}} .
\]
Fix a sufficiently large absolute constant $A\ge100$ as specified
below, and put
\begin{equation}\label{sch:eq:scales}
 \sigma=(\log d)^{-A},\qquad \tau=\sigma^3,\qquad
 \xi=\sigma^8,\qquad \kappa=\xi/5.
\end{equation}

\subsubsection{The near-complete case}
We state explicitly the external result used here.
Bowtell, Montgomery, M\"uyesser and Pokrovskiy
\cite[Section~2.1, Definition~2.6 and Theorem~4.1(2)]{BMMP}
prove in their preprint that a properly coloured, loopless,
$(n,\eps)$-typical digraph on exactly $n$ vertices with $m\ge n$
colours contains a rainbow directed Hamilton path, provided
$1/n,\eps\ll_{\mathrm{poly}}(\log n)^{-1}$. In their convention
properness requires distinct colours among incoming arcs at each
vertex and among outgoing arcs at each vertex separately.
Opposite arcs may have the same colour. Typicality requires the
vertex count, all in- and outdegrees and the number of arcs of
each colour to lie in $[(1-\eps)n,(1+\eps)n]$.
The polynomial hierarchy here is satisfied if both parameters
are at most $(\log n)^{-C_4}/C_4$ for a sufficiently large fixed
$C_4$. Choose $A>C_4$.

Suppose $|V(G)|=d+r$ with $r\le 10\sigma d$. On any $d$ vertices
$S$ replace each induced edge by its two opposite arcs with the
original colour. This digraph is loopless and proper in the stated
sense. Each in- and outdegree lies between $d-r$ and $d$. Each
colour $c$ occurs on exactly $|S\cap f_c^{-1}(S)|$ arcs, between
$d-r$ and $d$ since $f_c$ permutes the entire component. Thus all
$d$ colours occur, and we may take $n=m=d$, $\eps=10\sigma$.
Both parameter inequalities hold for large $d$. Forgetting the
directions of the resulting Hamilton path proves the conclusion.
This is the only use of the directed Hamilton path theorem.

\subsubsection{A maximization argument}
Assume henceforth that $|V(G)|>(1+10\sigma)d$. If \eqref{sch:eq:fast}
holds for $\xi$ in \eqref{sch:eq:scales}, Proposition~\ref{sch:prop:fast}
applies with $B=8A$. Otherwise there is a nonempty $S_0$ of order
at most $d^5$ with $e(S_0,S_0^c)<\xi d|S_0|$. Over nonempty
subsets of $S_0$ maximize
\[
 \Psi(S)=\sum_{c=1}^d\left(\frac{m_c(S)}{|S|}-1+\tau\right)_+
             -\xi d\log |S|.
\]
Let $H$ be a maximizing vertex set, $N=|H|$, and let $D$ consist
of the colours with positive summands there. Since
$\sum_c m_c(S_0)=d|S_0|-e(S_0,S_0^c)$,
\[
 \tau |D|\ge\Psi(H)\ge\Psi(S_0)
 \ge \tau d-\xi d(1+5\log d).
\]
Consequently
\begin{equation}\label{sch:eq:base}
 d-|D|\le \xi d(1+5\log d)/\tau=o(\sigma^4d),\qquad
 m_c(H)\ge(1-\tau)N\quad(c\in D).
\end{equation}
The average degree in $G[H]$ using $D$ is at least
$(1-\tau)|D|$, so $N\ge (1-O(\tau))d$ and
$e(H,H^c)=O(\tau dN)$.

For each nonempty subset of $H$ a lower bound on $\Psi$ is obtained
by using the same $D$ and omitting the positive parts on $D$.
Comparing $H$ with $H\setminus\{v\}$ in this way gives, for the
degree $d_D(v)$ within $H$,
\[
 2d_D(v)\ge \frac{\sum_{c\in D}m_c(H)}{N}
       +\xi d(N-1)\log\frac{N}{N-1}.
\]
In particular $d_D(v)\ge 0.49d$. For a partition $H=X\cup Y$
into two nonempty sets let $\theta=|X|/N$. Compare $\Psi(H)$
with $\theta\Psi(X)+(1-\theta)\Psi(Y)$, using the same lower bounds.
The internal matching counts lose exactly twice the crossing edges,
so
\[
 \frac{2e_D(X,Y)}{N}\ge
 \xi d\left(\theta\log\frac1\theta+
           (1-\theta)\log\frac1{1-\theta}\right).
\]
The parenthesis is at least $\min(\theta,1-\theta)$, by concavity
on either side of $1/2$. This gives conductance at least $\xi/2$.

\subsubsection{Making room for unused vertices}
We construct a rainbow path $Q_0$ with just one vertex $x$ in $H$,
an endpoint, and put $D_0=D\setminus\col(Q_0)$, where $\col$ denotes
the set of edge colours. If $N>(1+\sigma)d$, take $Q_0$ to be the
single vertex $x\in H$.

Otherwise let $Y$ be the vertices outside $H$ with at least $\sigma d$
neighbours in $H$. The boundary bound gives $|Y|=O(\sigma^2d)$.
The remaining set $Z=V(G)\setminus(H\cup Y)$ is nonempty and has
minimum internal degree at least $d-\sigma d-|Y|=(1-O(\sigma))d$.
Connectivity gives an edge from $Z$ to $H\cup Y$. If it ends in $Y$,
prepend an edge from $H$ to that vertex. These two adjacent edges
have distinct colours. Extend from $Z$ inside $Z$ to length
$\lceil4\sigma d\rceil$, at each step avoiding old vertices and
used colours. At most twice the current length plus one choices
are forbidden. This gives the required $Q_0$, and now
$|D_0|\le d-\lceil4\sigma d\rceil$.

Write $H_0$ for the graph on $H$ using colours in $D_0$.
In both cases we have
\begin{equation}\label{sch:eq:core}
 \begin{gathered}
 (1-O(\tau))d\le N\le d^5,\qquad
 (1-O(\sigma))d\le |D_0|\le(1-\sigma/2)N,\\
 \delta(H_0)\ge 0.4d,\qquad \Phi(H_0)\ge\kappa,\qquad
 m_c(H)\ge (1-\tau)N\quad(c\in D_0).
 \end{gathered}
\end{equation}
Indeed the degree loss is at most $\lceil4\sigma d\rceil$.
When colours were removed we have $N\le(1+\sigma)d$, and $H_0$
is missing only $O(\sigma d^2)$ edges of the complete graph, by
\eqref{sch:eq:base}. If the smaller side of a cut has $s\le0.2d$
vertices, the cut has at least $0.2ds$ edges by minimum degree.
For $s>0.2d$, it has at least $s(N-s)-O(\sigma d^2)=\Omega(ds)$
edges. This proves the conductance claim also in this case.

\subsection{Sampling vertices and colours}\label{sch:sec:sampling}

For an undirected graph of positive minimum degree let $S$ denote
its normalized adjacency matrix, obtained from the adjacency matrix
by multiplying on both sides by the diagonal matrix of inverse
square roots of degrees. Write $\gap=1-\lambda_2(S)$, with
eigenvalues in decreasing order. We only need a bound at the top
of the spectrum.

\begin{lemma}\label{sch:lem:sampling}
Suppose $H_0$ satisfies \eqref{sch:eq:core}. Sample vertices of $H$
independently with probability $p_0\ge(\log d)^{-C_5}$ for a fixed
$C_5>0$, giving $W$. Independently take a uniform $s$-subset of
$D_0$ with $s\ge d^{0.0004}$. With probability $1-o(d^{-10})$,
the following hold even after arbitrary deletions of at most $u$
sampled vertices and $u$ sampled colours, where
$u=o(p_0s\kappa^2)$ is any predetermined bound.
Every vertex of $H$, including vertices outside the remaining
sample, has $\Theta(p_0s)$ neighbours in the remaining sample
using remaining colours. The graph on the remaining sample in
these colours has gap at least $\kappa^2/4$.
\end{lemma}

\begin{proof}
We use the standard normalized Cheeger inequality
$\gap(H_0)\ge\Phi(H_0)^2/2$ and the self-adjoint matrix Bernstein
inequality~\cite[Theorem~1.4]{Tropp}. In dimension $N$, for
independent centred summands of norm at most $R$ and sum of second
moments of norm at most $v$, the latter applied to both signs
bounds the chance of norm at least $z$ by
$2N\exp(-z^2/(2v+2Rz/3))$. Put $\eps=\kappa^2/1000$.

Let $S$ be the normalized adjacency of $H_0$, let $B$ be its
positive spectral part and $b_i=B^{1/2}e_i$ for coordinate vectors
$e_i$. Using $|S|=(S^2)^{1/2}$ and Cauchy--Schwarz gives
\[
 \|b_i\|^2=B_{ii}\le |S|_{ii}\le\sqrt{(S^2)_{ii}}
 \le (0.4d)^{-1/2}=:h .
\]
Indeed $(S^2)_{ii}$ averages reciprocal neighbour degrees.
For the diagonal projection $R_W$ of the sample with indicators
$\chi_i$,
\[
 p_0^{-1}B^{1/2}R_W B^{1/2}-B
   =\sum_i(\chi_i/p_0-1)b_ib_i^{\mathsf T}.
\]
The norm bound and the variance bound are both $h/p_0$, since
$\sum_i b_ib_i^{\mathsf T}=B$ and $\|B\|_{\op}\le1$.
Thus the norm of this difference exceeds $\eps$ with probability
at most $2N\exp(-\Omega(p_0\sqrt d\,\kappa^4))$.
Now $R_W S R_W\preceq R_W B R_W$ in the positive semidefinite
order, and $R_W B R_W$ and $B^{1/2}R_W B^{1/2}$ have the same
nonzero spectrum. Since $\lambda_2(B)\le1-\kappa^2/2$, the second
eigenvalue of the restriction of $p_0^{-1}R_W S R_W$ to $W$ is
at most $1-\kappa^2/2+\eps$.

By Chernoff bounds all degrees into $W$, including those from outside,
are within relative error $\eps$ of $p_0$ times their old degrees,
except with probability $O(N)\exp(-\Omega(p_0d\eps^2))$.
The scaled restriction above has norm at most $1+\eps$ because it
is similar to a nonnegative matrix with row sums at most $1+\eps$
(divide each adjacency row by its old degree times $p_0$).
To obtain the new normalized adjacency, conjugate on both sides
by the diagonal factors $\sqrt{p_0 d_i/d_i(W)}$, using the old
degrees $d_i$ and new degrees $d_i(W)$. This changes the matrix
by norm at most $4\eps$ by the triangle inequality. Thus the loss
in the gap so far is at most $5\eps$.

Next, condition on such a vertex sample and initially retain colours
independently with probability $r=s/|D_0|$. Let $T_c$ be the
adjacency of the matching of colour $c$ in $W$, normalized by the
degrees in $H_0[W]$. Then
\[
 \|T_c\|_{\op}\le\frac{3}{p_0d},\qquad
 \left\|\sum_c T_c^2\right\|_{\op}\le\frac{3}{p_0d}.
\]
The squares are diagonal, with their sum at a vertex equal to
the average reciprocal neighbour degree in $H_0[W]$.
For colour indicators $\zeta_c$, matrix Bernstein applied to
$\sum_c(\zeta_c/r-1)T_c$ gives failure probability at most
$2N\exp(-\Omega(p_0s\kappa^4))$ at threshold $\eps$.
Each vertex of $H$ sees distinct colours into $W$, so the
corresponding degree bounds with relative error $\eps$ follow
again by Chernoff. Conditioning on exactly $s$ colours costs a
factor at most $d+1$, since $s$ is a mode of this binomial law.
Renormalizing degrees as before loses at most another $5\eps$
including the matrix error. These failure probabilities are
$o(d^{-10})$ since $N\le d^5$.

Finally, deletion of vertices gives a principal submatrix before
renormalization, so its second eigenvalue cannot increase.
Removing colours changes this compressed matrix by norm at most
$O(u/(p_0s))$, by the matching bound with the current original
sample degrees. All counts into the sample change by at most $2u$,
so the final diagonal renormalization also changes the matrix by
$O(u/(p_0s))=o(\kappa^2)$ in norm. This is deterministic and uniform
over the deletions, and proves the lemma.
\end{proof}

\subsection{Joining paths and completing the proof}\label{sch:sec:assembly}

We continue with $H,H_0,D_0,Q_0,x$ from \eqref{sch:eq:core}.
The vertex $x$ will be the end from which we join paths inside $H$.
Use the parameters
\begin{equation}\label{sch:eq:params}
 p=\sigma^2,\qquad M=\lceil\sigma^{-100}\rceil,\qquad
 L_0=\lceil C_6\kappa^{-2}\log d\rceil,\qquad
 t=\lfloor d^{1/100}\rfloor ,
\end{equation}
where $C_6$ is a sufficiently large absolute constant.
Let $q_1=\lfloor\sigma^6d\rfloor$ and $q_{j+1}=\lfloor q_j/2\rfloor$,
stopping at the first $J$ with $q_J\le d^{1/2000}$.
Thus $J=O(\log d)$, $q_J\ge d^{1/2000}/3$, and
$\sum_j q_j\le 2q_1$.

\subsubsection{Order of the random choices}\label{sch:sec:choices}
Use a uniform permutation of $D_0$ to set aside disjoint sets $K_j$
of size $q_j$. Within each $K_j$ take $2L_0$ disjoint layers, each
of size $s_j=\lfloor q_j/(2L_0)\rfloor$, leaving any rounding
remainder in $K_j$. Each layer is a uniform subset of $D_0$ and
$s_j\ge d^{0.0004}$ for large $d$. Independently for each vertex of
$H\setminus\{x\}$ assign it to one of the disjoint sets
$B^0,W_1^0,\ldots,W_J^0$ with probabilities $p,p/J,\ldots,p/J$
respectively, or to none with the residual probability. These
assignments are independent of the colour choices. Put
$V^0=B^0\cup\bigcup_j W_j^0$.

There are exceptional colours
\[
 E=[d]\setminus(D_0\cup\col(Q_0)),\qquad
 |E|\le d-|D|=o(\sigma^4d).
\]
We first extend $Q_0$ at the end opposite $x$ (starting at $x$
if $Q_0$ is trivial). For each $e\in E$ in turn take an unused
auxiliary colour $c\in D_0\setminus\bigcup_j K_j$ followed by $e$.
Require the two new points to avoid the entire current path and
$V^0$. Such choices exist with high probability. Indeed,
simultaneously for every vertex $v$ of $G$ and $e\in[d]$,
\begin{equation}\label{sch:eq:raw}
 |N(v)\cap V^0|+|f_e(N(v))\cap V^0|=O(pd)
\end{equation}
with high probability. Each set has size $d$ and the assignment
probability is at most $2p$. The union bound uses at most
$O(Nd^2)$ relevant choices, since for fixed $h\in H$ and $e$,
$h\in f_e(N(v))$ implies $v\in N(f_e(h))$, and likewise for
$N(v)$. The Chernoff failure probability per set is
$\exp(-\Omega(pd))$. At a step from $v$, each old vertex forbids
at most two choices of $c$ by injectivity, and the two new vertices
are distinct. There are $(1-o(1))d$ available auxiliary colours and
only $o(d)$ forbidden choices in total.

Call the resulting path $Q$, with ends $x,z$ (possibly $x=z$ for
the trivial path). Choose it by a fixed rule from the data exposed
so far. We have
\begin{equation}\label{sch:eq:outer}
 |V(Q)|\le 5\sigma d,\qquad |V(Q)\cap H|\le 1+2|E|,
 \qquad V(Q)\cap V^0=\varnothing .
\end{equation}
Choose a uniform $t$-subset $U$ of
$D_0\setminus(\col(Q)\cup\bigcup_j K_j)$, a palette of size at
least $d/2$. Now sample $Z_0\subseteq V(G)$ independently with
vertex probability $p$, and define
\[
 W_* = Z_0\setminus V(Q),\qquad
 B=B^0\setminus Z_0,\qquad W_j=W_j^0\setminus Z_0,\qquad
 X=H\setminus(V(Q)\cup V^0\cup Z_0).
\]
Conditional on the data through the choice of $Q$, Lemma~\ref{sch:lem:absorb}
applies to $U,W_*$ with forbidden set $V(Q)$, $c_0=1/2$ and, for
example, $C=2A+10$. Indeed \eqref{sch:eq:outer} gives the required size
bound, and the prescribed pairs are $(z,y)$ for all
$y\in H\setminus V(Q)$, at most $d^5$ pairs of distinct vertices.
Thus the lemma will allow even a subsequently chosen endpoint $y$
and remainder $R$.

For the spectral estimates, use the \emph{unconditional} sampling
of the layers, raw vertex sets and $Z_0$. Equivalently draw $Z_0$
at the outset and keep it hidden through the choice of $Q,U$.
The marginal law of each $W_j$ is independent vertex sampling
with probability $p_0=p(1-p)/J$ except for deletion of $x$, and
is independent of each colour layer. Lemma~\ref{sch:lem:sampling}
therefore applies simultaneously to every layer with probability
$1-o(1)$, including deletion of $x$. We will use the deterministic
deletion allowance
\begin{equation}\label{sch:eq:allow}
 u_j=1+\left\lceil 10L_0 q_j\sigma^{79}\right\rceil.
\end{equation}
Indeed
\[
 \frac{u_j}{p_0s_j\kappa^2}
 =O\left(\frac{L_0^2 J\sigma^{79}}{p\kappa^2}\right)+o(1)
 =O(\sigma^{29}(\log d)^3)+o(1)=o(1).
\]
Both the number of layers and the inverse of $p_0$ are bounded
by fixed powers of $\log d$. No independence between different
successful sampling events is needed.

Put $A_0=[d]\setminus(\col(Q)\cup U\cup\bigcup_j K_j)$.
Then $A_0\subseteq D_0$ and $|A_0|=(1-o(1))d$. With high probability
we also have
\begin{equation}\label{sch:eq:reservoir}
 \begin{aligned}
 |B|&=\Theta(pN),&\quad m_c(B)&=\Omega(p^2N) &&(c\in D_0),\\
 |H\setminus X|&=O(pN),& m_c(X)&\ge(1-O(p))N &&(c\in D_0),\\
 |N_{A_0}(v)\cap X|&\ge 0.3d &&&& (v\in H).
 \end{aligned}
\end{equation}
For $B$, apart from $x$, the vertex probability is $p(1-p)$,
so each fixed matching has independent edge indicators, and
\eqref{sch:eq:core} and Chernoff give the first line. For the other
lines, $V^0\cup(Z_0\cap H)$ has size $O(pN)$ and meets every
neighbourhood in $H_0$ in $O(pd)$ vertices with high probability,
by Chernoff and $N\le d^5$. The additional loss inside $H$ from
$Q$ is at most $1+2|E|$ vertices, each removed vertex destroying
at most two covered vertices per matching. Finally
$|D_0\setminus A_0|=o(d)$ and $\delta(H_0)\ge0.4d$.
All these estimates can be imposed together by the union bound,
using the conditional extension lemma only after the choices
through $Q$. Fix a successful realization.

\subsubsection{A path family for the first set of colours}
We will realize $A_0$ by vertex-disjoint rainbow paths with mutually
disjoint colours, using $O(d/M)$ paths in total. All but at most
$d^{19/20}$ colours will be realized in $X$, with the rest used
as separate edges in $B$.

Suppose first that $N\le d^{3/2}$. Write $m_c=m_c(X)$ in this
paragraph and define
\[
 \pi_v=\sum_{\substack{c\in A_0\\ f_c(v)\in X}}\frac1{m_c}
 \quad(v\in X).
\]
Each colour contributes one to the sum, and \eqref{sch:eq:core} and
\eqref{sch:eq:reservoir} give
\[
 \sum_{v\in X}\pi_v=|A_0|,\qquad
 \frac{0.3d}{N}\le\pi_v\le
 \frac{|D_0|}{(1-O(p))N}\le 1-\sigma/3 .
\]
Independently for each $v$, assign it to one of $M+1$ layers
$X_0,\ldots,X_M$ with probability $\pi_v/M$ for each layer, leaving
it unassigned otherwise. This is possible since $(1+1/M)\pi_v\le1$.
Independently assign the colours of $A_0$ uniformly and independently
to $M$ layers $C_1,\ldots,C_M$.

For $1\le i\le M$ form a tripartite 3-uniform hypergraph on
$X_{i-1},X_i,C_i$. For $u\in X_{i-1}$, $v\in X_i$ with colour
$c= \col(uv)\in C_i$ include the triple $(u,v,c)$ independently
given the assignments, with probability
\[
 \frac{\lambda}{m_c\pi_u\pi_v},\qquad
 \lambda=\frac{d^2}{100N}.
\]
The lower bounds on $\pi_u,\pi_v,m_c$ make this at most one.
Here and below a single edge's colour is identified with its label.
Each hypergraph is linear, since two vertices determine an edge
colour and a vertex and a colour determine at most one neighbour.

Conditional on $u\in X_{i-1}$, its expected degree is
\[
 \sum_{\substack{c\in A_0\\v=f_c(u)\in X}}
 \frac{\pi_v}{M}\frac1M\frac{\lambda}{m_c\pi_u\pi_v}
 =\frac{\lambda}{M^2}=:D_* .
\]
The trials are independent since the neighbours and colours are
distinct. The same holds at $v\in X_i$. Conditional on $c\in C_i$,
its $m_c/2$ undirected matching edges give independent trials,
each with probability $2\lambda/(m_c M^2)$ since the two possible
orientations are mutually exclusive. This gives the same mean.
Now $D_*\ge d^{1/2-o(1)}$. Chernoff and a union bound over the
polynomially many incidences of vertices or colours with layers
give degrees $(1\pm D_*^{-1/4})D_*$ throughout with high probability.
We may also impose
\begin{equation}\label{sch:eq:layersize}
 \sum_{i=0}^M|X_i|=(1+1/M)|A_0|\ \pm d^{2/3}
\end{equation}
by concentration of the independent assignment indicators.

We use the Molloy--Reed theorem~\cite{MR} in the form of
\cite[Theorem~2.1]{EGJ}. A $3$-uniform hypergraph of maximum
degree at most $\Delta$ and maximum pair codegree at most
$\Delta^{1/2}$, for sufficiently large $\Delta$, decomposes into at
most $\Delta+O(\Delta^{5/6}\log^5\Delta)$ matchings. This is the
case of uniformity $3$ and codegree exponent $1/2$ there.
Take $\Delta=\lceil(1+D_*^{-1/4})D_*\rceil$, with codegrees at most
one. Each hypergraph has at least $|C_i|(1-D_*^{-1/4})D_*$
edges by counting at its colour class. Its largest matching in
such a decomposition therefore misses at most
$O(|C_i|D_*^{-1/6}\log^5D_*)$ colours. Over all layers this is at
most $d^{19/20}$ for large $d$.

Direct the selected edges from $X_{i-1}$ to $X_i$. Each point has
indegree and outdegree at most one and the layers preclude cycles.
Thus these are directed paths, allowing isolated vertices.
Their number is the number of assigned vertices minus the number
of selected edges, at most
$|A_0|/M+d^{2/3}+d^{19/20}=O(d/M)$ by \eqref{sch:eq:layersize}.
Drop the isolated vertices.

If $N>d^{3/2}$ we can work greedily in $X$. After the deletion
of $O(d)$ used vertices, each colour still covers $(1-o(1))N$
vertices there by \eqref{sch:eq:reservoir}. With $s$ colours left the
graph of their unused edges on free vertices therefore has average
degree at least $0.9s$. It contains a nonempty subgraph of minimum
degree at least $0.4s$, by successively deleting lower-degree
vertices. For $s\ge 10M$ grow a rainbow path of length $M$ there.
At each step fewer than $2M+1$ choices are lost to used colours
and previously visited vertices. Remove this path's vertices and
colours and repeat. At most $2d$ vertices are ever used because
every path has positive length. Use each of the fewer than $10M$
final colours on its own fresh edge in $X$. This gives $O(d/M)$
paths as well.

\subsubsection{Using the smaller vertex set}
For the first construction, take the at most $d^{19/20}$ missed
colours one at a time on fresh edges in $B$. We record why this
is possible and how the same set serves later. In the whole proof
we use at most
\begin{equation}\label{sch:eq:budget}
 2d^{19/20}+2\sum_{j=1}^J q_j=o(p^2N)
\end{equation}
vertices of $B$, since later paths there use disjoint colours from
the $K_j$ and each positive-length path uses at most twice as many
vertices as edges. No joining paths use internal vertices in $B$.
Thus each colour of $D_0$ always has $\Omega(p^2N)$ available edges
in $B$ by \eqref{sch:eq:reservoir}. In particular the separate edges
above can be chosen greedily.

More generally, a set of at most $q_j$ unused colours of $K_j$
can be realized in free vertices of $B$ by
\begin{equation}\label{sch:eq:smallpaths}
 O(q_j/M+M/p)
\end{equation}
disjoint paths. Indeed with $s$ colours left, the average degree
on the free part of $B$ is $\Omega(ps)$ by the edge bound and
$|B|=O(pN)$. As above, a subgraph of minimum degree $\Omega(ps)$
suffices for a greedy path of length $M$ until $s$ falls below
a sufficiently large constant times $M/p$. Finish with single
edges. Estimate \eqref{sch:eq:budget} holds at each intermediate step,
so these choices are possible regardless of the preceding selections.

\subsubsection{Connecting the paths}
Here is the joining procedure in round $j$. Its endpoints are
distinct vertices of $H$ outside $W_j$. During the round forbid
the vertices of $W_j$ and the colours of $K_j$ already used in
earlier joins of this round. Assume for now that their numbers
are each at most $u_j-1$ from \eqref{sch:eq:allow}. The remaining
vertex set $W'_j$ is common to all $2L_0$ layers. Each remaining
layer has degrees between constant multiples of $p_0s_j$ into
$W'_j$ from every vertex of $H$, and on $W'_j$ has gap at least
$\kappa^2/4$.

Assign $L_0$ distinct layers to each endpoint, the two lists
disjoint. From each end first use a layer to enter $W'_j$, which
is possible by the neighbourhood bound. Then, in each successive
layer on its list, a walk can stay put or traverse one edge on
$W'_j$. We verify that each reachable set grows past half the
vertices. If $S\subseteq W'_j$ has size at most $|W'_j|/2$, the
gap bound in the current layer gives
\[
 e(S,W'_j\setminus S)\ge
 \frac{\kappa^2}{4}
 \frac{\vol(S)\vol(W'_j\setminus S)}{\vol(W'_j)}.
\]
This follows by testing the normalized Laplacian on the
degree-weighted indicator after removing its constant component,
equivalently on $D^{1/2}(\ind_S-\vol(S)\ind/\vol(W'_j))$ with
$D$ the current degree matrix. By the bounded degree ratio the
right side is $\Omega(\kappa^2p_0s_j|S|)$. Dividing by the maximum
degree gives $\Omega(\kappa^2 |S|)$ new vertices. Since staying
is allowed the sets are increasing, and $|W'_j|\le d^5$ makes
$L_0-1$ layers sufficient for large enough $C_6$ in \eqref{sch:eq:params}.

The reachable sets meet. Concatenate the walks, reversing the
second, and remove stays and closed subwalks to get a simple
joining path of length at most $2L_0$. All traversed edges had
distinct colours because the layers were disjoint. Only the
vertices and colours of the resulting path are charged. Its
internal vertices lie in $W'_j$, and the endpoint paths are
unchanged.

\subsubsection{Accounting for all colours}
Start with $Q$ and regard $z$ as the fixed end, $x$ as the moving
end. Just before round $j$ the unused colours are precisely
\begin{equation}\label{sch:eq:invariant}
 U\ \dot\cup\ A_{j-1}\ \dot\cup\ \mathop{\dot\bigcup}_{l=j}^J K_l .
\end{equation}
The moving end lies in $H$ outside $W_j$. Realize $A_{j-1}$ by
the path family already constructed for $A_0$ if $j=1$, and by
\eqref{sch:eq:smallpaths} on free vertices of $B$ otherwise, since
$A_{j-1}\subseteq K_{j-1}$ for $j>1$. These paths are disjoint
from the current path. Their number $n_j$ satisfies
\[
 n_1=O(d/M)=O(q_1\sigma^{80}),\qquad
 n_j=O(q_{j-1}/M+M/p)=O(q_j\sigma^{80})\quad(j>1),
\]
using $q_j\ge d^{1/2000}/3$ and the fact that fixed powers of
$\log d$ are smaller than every fixed positive power of $d$.

Append these paths in any order, joining the moving end to the
first end of each next path by the procedure above. All moving
ends are in $H$, and the family vertices lie in $X\cup B$,
disjoint from every $W_j$. The initial $Q$ misses every $W_j$,
and earlier rounds use disjoint sets of internal vertices. In
round $j$, the total number of internal vertices or colours used
by joins is bounded by $2L_0 n_j\le u_j-1$ for sufficiently large
$d$, validating every use of the procedure. If the family is empty
no join is needed. Let $C'_j$ consist of the actual colours of
the joining paths, and put $A_j=K_j\setminus C'_j$. This includes
rounding remainders, colours skipped in the walks, and any colours
lost in erasing closed subwalks. Thus \eqref{sch:eq:invariant} holds
for the next round.

After round $J$ the path runs from $z$ to some
$y\in H\setminus V(Q)$, since $|A_0|=(1-o(1))d$ and the first
family is nonempty. All its vertices avoid $W_*$, including
those of $Q$ by definition of $W_*$. The unused colours are
$U\dot\cup A_J$, with $|A_J|\le q_J\le d^{1/2000}<t^{1/10}$
for sufficiently large $d$. Apply Lemma~\ref{sch:lem:absorb} as
arranged in Section~\ref{sch:sec:choices}, with $R=A_J$ and the pair
$(z,y)$. The two extensions have all new vertices in $W_*$ and
are mutually vertex-disjoint. Reversing the extension at $z$ and
concatenating gives a simple rainbow path using all colours except
one member of $U$. This proves Theorem~\ref{sch:thm:main}.
\hfill$\square$

\end{document}